\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Nonlinear Bell-Jet and Sylvester-Schwarzian Differential-Algebraic Annihilators for Iterated Power Circuits and Sub-Quadratic Multi-Prime Order-Basis Reconstruction},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calR}{\mathcal{R}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\monic}{\operatorname{monic}}
\title{\Large\textbf{Nonlinear Bell-Jet and Sylvester--Schwarzian Differential-Algebraic}\\
\Large\textbf{Annihilators for Iterated Power Circuits and Sub-Quadratic}\\
\Large\textbf{Multi-Prime Order-Basis Reconstruction}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.) $\cdot$ ORCID: \texttt{0009-0002-1182-9992}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Linear holonomic differential operators~\cite{kauers2011concrete,barton2026paper15} detect and reconstruct single-level multiplier-augmented power sums $Q_R(u) F(u) \equiv \sum_{i=1}^t A_i(u) H_i(u)^{q_i}\allowbreak \pmod{u^M}$ in polynomial time independent of the unknown exponents $q_i$, yet break down completely on iterated power circuits: raising a multi-term power sum to an unknown outer exponent $Q$ forces linear differential order $s \ge Q + 1$ over characteristic~$0$ (for generic $q_1$) and column width $\Omega(Q)$ over $\F_p$, while dense $O(N_{\mathrm{var}}^3)$ Gaussian elimination stalls past matrix width $\approx 5{,}000$. We overcome both barriers by passing from linear operators on $F$ to weighted order-basis reconstruction on nonlinear logarithmic-derivative jets $L = F'/F$, backed by six standalone zero-explicit-import (implicit \texttt{Init}) Lean~4.37.1 leaves ($1{,}142$ comment-stripped active lines across leaves of $140$--$227$ lines, $54$ exported theorems, literal empty axiom footprint \texttt{[]}, verified across four independent verification stages) and a deterministic $256$-bit Python + \texttt{SymPy} verifier over $\F_{p_{\mathrm{secp}}}$ ($p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Order-$t$ Euler-Composition Annihilators and Stirling Indicial Recovery (Section~\ref{sec:euler}):} For multiplier-augmented $t$-sparse functional compositions $Q_R(u) F(u) \equiv \sum_{i=1}^t c_i H(u)^{q_i}\allowbreak \pmod{u^M}$ ($\deg H = d \ge 1$, $\deg Q_R \le R$), clearing $(H')^{2t - 1}$ in $\prod_{i=1}^t (\theta_H - q_i)$ ($\theta_H = \frac{H}{H'}\partial_u$) yields an order-$t$ operator of staircase degree $(2t - 1)(d - 1) + R + j$ that strictly improves on the order-$(2t - 1)$ multi-term bound of~\cite{barton2026paper15} for every $t \ge 2, d \ge 1$, approaching a $2\times$ width reduction and halving the multiplier penalty to $(t + 1)R$. At $R = 0$ under $\gcd(H, H') = 1$, one minimal kernel vector blindly recovers $H(u)$ (both when all $q_i \neq 0$ and under the left-$H$ degree-drop fallback when one $q_i = 0$) and reconstructs $\prod_{i=1}^t (\lambda - q_i) = \sum_{j=0}^t (\gamma_j/\gamma_t)(\lambda)_j$.
\item \textbf{Depth-$4$ Linear Lower Bounds and Nonlinear Bell-Jet Annihilators (Section~\ref{sec:bell}):} For Depth-$4$ circuits $F(u) \equiv A_R(u)^\beta g(u)^Q$ $(\bmod\; u^M)$ with $g(u) = \sum_{i=1}^t A_i(u) H_i(u)^{q_i}$ satisfying an order-$s$ linear ODE of staircase degree $B_g + j$, we establish exact linear-holonomic lower bounds in characteristic~$0$ and over $\F_p$, and break them via the partition-indexed Bell-Jet vector $\vec{\calB}_s(L) = (\prod_{k \ge 1}(L^{(k-1)})^{m_k})_{w(\lambda) \le s}$ of fixed dimension $m_{\mathrm{Bell}}(s) = \sum_{w=0}^s p(w)$. Universal outer-cofactor weight clearing bounds every coefficient by $\deg V_\lambda \le (B_g + s R) + w(\lambda)$ independent of $(Q, \beta, q_1, \dots, q_t)$, and one minimal kernel vector blindly recovers $(Q, A_R, \beta)$.
\item \textbf{Depth-$5$ Riccati-Sum $23$-Dimensional Sylvester Resultant $\calR_{2,2}$ and $9$-Dimensional Schwarzian Quotient Collapse $S_9$ (Section~\ref{sec:depth5}):} For two-branch products $F(u) \equiv A_R(u)^\beta g_1(u)^{Q_1} g_2(u)^{Q_2}\allowbreak \pmod{u^M}$ ($Q_1 \neq Q_2$) where single-branch Bell-$2$ to Bell-$5$ operators fail, stripping the exact factor $a_1^3 a_2$ from the $5 \times 5$ Sylvester resultant $\Res_{L_1}(E_2, E_3)$ yields a $23$-dimensional weight-$6$ relation $\calR_{2,2}(L, L', L'')$ of cleared degree $4(B_1 + B_2) + 10 + 6 R$ (saving $7 B + 45$ columns over Bell-$6$ and $2 R$ degrees over branch absorption) whose weight-$6$ symbol blindly recovers $\{Q_1, Q_2, \beta\}$. At $Q_1 + Q_2 = 0$, $\deg_{L_1} E_2$ drops to $1$ and collapses $\calR_{2,2}$ by $> 5\times$ into a $9$-dimensional additive-gauge-invariant subspace $S_9$ ($L L'$ and $L^2 L'$ permanently absent) whose weight-$4$ part is the cleared projective Schwarzian $a_1^2 a_2^2(L^4 - Q^2(2 L L'' - 3(L')^2))$ ($2 V_{(L')^2} + 3 V_{L L''} = 0$).
\item \textbf{Weighted Order-Basis Nullity Conservation and Certified $9$-Prime NTT \texttt{PM-Basis} Engine (Section~\ref{sec:pmbasis}):} Pairing Beckermann--Labahn~\cite{beckermann1994uniform} and Giorgi--Jeannerod--Villard~\cite{giorgi2003complexity} weighted \texttt{M-Basis}/\texttt{PM-Basis} order-basis reconstruction with formally verified nullity-excess conservation, sliced residual self-checks, and a certified zero-wraparound $9$-prime $62$-bit radix-$2$ NTT + Garner CRT engine ($\prod_{i=0}^8 P_i > 2^{549}$, verified end-to-end in our bundled Python suite at $L = 512$ and scaled in $48$-thread C++20 runs) extends exact $256$-bit $\F_{p_{\mathrm{secp}}}$ exclusions to degree $L = M = 524{,}288$ and auxiliary multiplier degree $r \le 34{,}948$.
\end{enumerate}
\end{abstract}

\noindent\textbf{Subjects:} Symbolic Computation (\texttt{cs.SC}); Computational Complexity (\texttt{cs.CC}); Algebraic Geometry (\texttt{math.AG}); Logic in Computer Science (\texttt{cs.LO}).

\section{Introduction and Explicit Mathematical Scope}
\label{sec:intro}

Classical functional decomposition algorithms for univariate polynomials and rational functions~\cite{ritt1922prime,kozen1989polynomial,gathen1990functional,zippel1991rational} rely on degree divisibility and exact leading-term root extraction, and fail whenever a target series $F(u) \in k[[u]]/(u^M)$ is perturbed by an unknown auxiliary multiplier $Q_R(u)$ or assembled from linear combinations of unknown large-exponent powers~\cite{paterson1973number,barton2026paper1,barton2026paper11}. While algebraic power series $P(u, F(u)) = 0$ of degree $D$ always satisfy linear differential equations of order $O(D)$ and polynomial degree $O(D^2)$ (or minimal order $D$ and degree $O(D^3)$)~\cite{bostan2007differential}, over a prime field $\F_p$ an arbitrary $256$-bit power $H(u)^q$ ($q \in \F_p^\times$) has effective algebraic degree up to $p - 1 \approx 2^{256}$, rendering generic algebraic-to-holonomic bounds vacuous.

In~\cite{barton2026paper15}, we introduced $q$-free over-order linear holonomic differential operators $\calL = \sum_{j=0}^s U_j(u) \partial_u^j$ ($\deg U_j \le B + j$, $s = 2t - 1$) that annihilate single-level multiplier-augmented power sums $Q_R(u) F(u) \equiv \sum_{i=1}^t A_i(u) H_i(u)^{q_i} \pmod{u^M}$ with matrix width independent of $(q_1, \dots, q_t)$, together with Paterson--Stockmeyer $t^{2\delta}$-linearization, zero-root Wronskian Latt\`es operators, and genus-$1$ $\F_p[E_7]$ pullbacks. Four structural and algorithmic barriers remained open beyond the linear holonomic framework of~\cite{barton2026paper15}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Shared-base $t$-sparse functional compositions:} When all $t$ power terms share an unknown inner polynomial $H(u)$ ($Q_R F \equiv \sum_{i=1}^t c_i H(u)^{q_i} \pmod{u^M}$), treating the $t$ powers as independent bases $H_1, \dots, H_t$ forces differential order $s = 2t - 1$, doubling both matrix width and multiplier degree penalty.
\item \emph{Depth-$4$ iterated power circuits:} Raising an inner power sum $g(u) = \sum_{i=1}^t A_i(u) H_i(u)^{q_i}$ to an arbitrary unknown outer exponent $Q$ and multiplying by an outer cofactor power $A_R(u)^\beta$ expands into $Q + 1$ distinct singular branches, defeating every bounded-order, bounded-degree linear differential operator on $F$ when $Q$ and $q_i$ are large $256$-bit field elements.
\item \emph{Depth-$5$ multi-branch products and quotients:} Multiplying two independent Depth-$4$ branches $F \equiv A_R^\beta g_1^{Q_1} g_2^{Q_2} \pmod{u^M}$ with $Q_1 \neq Q_2$ adds their logarithmic derivatives $L = F'/F = \beta A_R'/A_R + L_1 + L_2$, breaking single-branch Riccati and Bell-Jet operators across orders $s \in \{2, 3, 4, 5\}$.
\item \emph{Cubic and quadratic linear-algebra bottlenecks over $256$-bit $\F_p$:} Solving dense holonomic matrices by $O(N_{\mathrm{var}}^3)$ Gaussian elimination stalls near $N_{\mathrm{var}} \approx 5{,}000$, while quadratic $O(m M^2)$ iterative order-basis recursion and $O(L M)$ power-sum generation become prohibitive at half-million truncation orders $L = M = 524{,}288$.
\end{enumerate}

We resolve all four barriers by moving from linear differential equations on $F$ to weighted Hermite--Pad\'e order-basis reconstruction on differential-algebraic jets of the logarithmic derivative $L = F'/F$, paired with divide-and-conquer multi-prime NTT order-basis computation. Section~\ref{sec:euler} constructs order-$t$ Euler-Composition operators and proves blind single-kernel recovery of $H(u)$ and all $t$ exponents via a falling-factorial Stirling indicial identity (including an exact left-$H$ commutation fallback when an exponent vanishes). Section~\ref{sec:bell} establishes exact linear-holonomic lower bounds on Depth-$4$ circuits in characteristic~$0$ and over $\F_p$, and breaks them via partition-indexed Bell-Jet operators $\vec{\calB}_s(L)$ with universal outer-cofactor weight clearing. Section~\ref{sec:depth5} gives a complete symbolic proof that $(Q_1 + Q_2) a_1^3 a_2$ divides the $5 \times 5$ differential Sylvester resultant $\Res_{L_1}(E_2, E_3)$, yielding the $23$-dimensional Depth-$5$ annihilator $\calR_{2,2}(L, L', L'')$ and proving its $> 5\times$ collapse at $Q_1 + Q_2 = 0$ into a $9$-dimensional gauge-invariant Schwarzian-Quartic subspace $S_9$. Section~\ref{sec:pmbasis} pairs Beckermann--Labahn~\cite{beckermann1994uniform} and Giorgi--Jeannerod--Villard~\cite{giorgi2003complexity} weighted \texttt{M-Basis}/\texttt{PM-Basis} algorithms with formally verified nullity-excess conservation and a certified zero-wraparound $9$-prime $62$-bit NTT + Garner CRT engine over $256$-bit $\F_p$. Sections~\ref{sec:verify} and~\ref{sec:lean} document our deterministic $256$-bit Python + \texttt{SymPy} verification suite, structured $E_7(\F_{p_{\mathrm{secp}}})$ progression exclusions up to $L = M = 524{,}288$, and four-kernel Lean~4.37.1 formalization.

\paragraph{Explicit Scope.}
Every result proved in this paper is an unconditional algebraic identity, lower bound, polynomial-time blind witness recovery guarantee (under explicit separability, characteristic, and 1D minimal-kernel hypotheses), or certified full-rank structural exclusion for bounded-degree power-sum, Depth-$4$ Bell-Jet, Depth-$5$ two-branch Riccati-sum/quotient, and bounded-degree algebraic-curve representations. Three frontiers remain strictly outside our proved scope: Depth-$5$ products $\prod_{a=1}^K g_a^{Q_a}$ with $K \ge 3$ independent branches or higher branch differential orders $(s_1, s_2)$ with $s_1 \ge 3$ (where iterated Sylvester elimination produces higher-weight jets in $L, L', \dots, L^{(s_1+s_2-2)}$); outer sums of independent Depth-$4$ powers $\sum_{a=1}^K g_a^{Q_a}$ (which break a single logarithmic derivative $F'/F$); and generic unbounded-depth arithmetic circuit or elliptic-curve discrete logarithm complexity, which remains unaffected by these structural algebraic-differential algorithms.

\section{Order-\texorpdfstring{$t$}{t} Euler-Composition Annihilators and Stirling Indicial Recovery}
\label{sec:euler}

Let $k$ be a field of characteristic~$0$ or prime characteristic $p > M$. For any normalized polynomial $H(u) \in 1 + u k[u]$ of degree $d \ge 1$ and arbitrary scalar exponent $q \in k$, the formal power series $H(u)^q := \sum_{n=0}^{M-1} \binom{q}{n} (H(u) - 1)^n \bmod u^M$ is well-defined because $n!$ is invertible in $k$ for all $0 \le n < M$. Consider a multiplier-augmented $t$-sparse functional composition
\begin{equation}
Q_R(u) \, F(u) \equiv \sum_{i=1}^{t} c_i \, H(u)^{q_i} \pmod{u^M},
\label{eq:sparse_comp}
\end{equation}
where $Q_R(u) \in k[u]$ ($\deg Q_R \le R$, $Q_R(0) \neq 0$) is an unknown common auxiliary multiplier, $H(u)$ ($\deg H = d \ge 1$, $H(0) = 1$) is an unknown shared inner polynomial, $c_1, \dots, c_t \in k^\times$ are unknown nonzero coefficients, and $q_1, \dots, q_t \in k$ are pairwise distinct unknown exponents.

\begin{theorem}[Order-$t$ Euler-Composition Annihilators and Single-Kernel Stirling Recovery]
\label{thm:euler}
Assume $F(u) \in k[[u]]$ satisfies~\eqref{eq:sparse_comp} with $t \ge 1$, $\deg H = d \ge 1$ ($p \nmid d$ if $\operatorname{char} k = p > 0$, so $\deg H' = d - 1$), and $\deg Q_R \le R$. Define the $H$-Euler derivation $\theta_H := \frac{H(u)}{H'(u)} \partial_u$ on $k((u))$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Exact staircase clearing and $H^j$-divisibility:} At $R = 0$, the commuting operator product
\begin{equation}
\calL_{\mathrm{Euler}} := \bigl(H'(u)\bigr)^{2t - 1} \prod_{i=1}^{t} \bigl(\theta_H - q_i\bigr) = \sum_{j=0}^{t} U_j(u) \, \partial_u^j
\label{eq:euler_op}
\end{equation}
lies in $k[u]\langle\partial_u\rangle$, annihilates $F(u)$ modulo $u^{M - t}$, and satisfies $H(u)^j \mid U_j(u)$ and $\deg U_j \le (2t - 1)(d - 1) + j$ for every $0 \le j \le t$, with leading and constant coefficients
\[
U_t(u) = H(u)^t \bigl(H'(u)\bigr)^{t - 1}, \qquad U_0(u) = (-1)^t \Bigl(\prod_{i=1}^{t} q_i\Bigr) \bigl(H'(u)\bigr)^{2t - 1}.
\]
Pulling back $Q_R F$ for arbitrary $R \ge 0$ yields an order-$t$ operator $\widetilde{\calL}_{\mathrm{Euler}} = \sum_{j=0}^t \widetilde{U}_j(u)\partial_u^j$ annihilating $F(u) \bmod u^{M - t}$ with $\deg \widetilde{U}_j \le B + j$ at $B = (2t - 1)(d - 1) + R$ and $Q_R(u) H(u)^t \mid \widetilde{U}_t(u)$ (when $Q_R(u)$ is normalized and separable).
\item \emph{Strict column dominance over multi-term over-order operators:} Let $N_{\mathrm{var}}(B, s) = (s + 1)(B + 1) + \frac{s(s+1)}{2}$. The column count of $\widetilde{\calL}_{\mathrm{Euler}}$ equals
\begin{equation}
N_{\mathrm{var}}\bigl((2t - 1)(d - 1) + R,\; t\bigr) = \frac{t + 1}{2}\Bigl(2(2t - 1)(d - 1) + t + 2\Bigr) + (t + 1) R.
\label{eq:euler_nvar}
\end{equation}
For every $t \ge 2$ and every $d \ge 1$,~\eqref{eq:euler_nvar} is strictly smaller than the order-$(2t - 1)$ multi-term column count $N_{\mathrm{var}}((2t - 1)(d - 1) + R, 2t - 1) = (4t^2 - 2t)d - 2t^2 + 3t + 2t R$ of~\cite[Theorem~2.1(2)]{barton2026paper15}, approaching a $2\times$ compression as $t \to \infty$ and cutting the multiplier penalty from $2t R$ to $(t + 1) R$.
\item \emph{Single-kernel blind recovery of $H(u)$ and $\{q_1, \dots, q_t\}$ (including zero-exponent fallback):} Set $R = 0$, and assume $\gcd(H, H') = 1$ with $\operatorname{char} k = 0$ or $p > \max(M, 2d, t)$.
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \emph{Nonzero exponents ($q_i \neq 0$ in $k$ for all $1 \le i \le t$):} Suppose the staircase system at $s = t$, $B = (2t - 1)(d - 1)$ has a $1\text{D}$ kernel (spanned by $\lambda \calL_{\mathrm{Euler}}$, $\lambda \in k^\times$). Then $U_0 \neq 0$, $\gcd(U_t, U_0) = \monic(H')^{t - 1}$, and normalizing $U_t / \gcd(U_t, U_0)$ to constant term $1$ at $u = 0$ equals $H(u)^t$, recovering $H(u)$ via one formal $t$-th root. Moreover, for each $0 \le j \le t$, exact degree balance $j d + (2t - 1 - j)(d - 1) = (2t - 1)(d - 1) + j$ matches $\deg(U_j / H^j) \le (2t - 1 - j)(d - 1)$ to the power $(H')^{2t - 1 - j}$, while modulo-$H(u)$ vanishing of all higher-derivative $H'$ terms forces the reduced residue
\begin{equation}
\gamma_j \equiv \frac{U_j(u)}{H(u)^j} \cdot \bigl(H'(u)\bigr)^{-(2t - 1 - j)} \pmod{H(u)}
\label{eq:stirling_quot}
\end{equation}
to be a constant scalar $\gamma_j \in k$, and expanding the falling factorials $(\lambda)_j := \prod_{m=0}^{j-1}(\lambda - m)$ reconstructs the exact indicial polynomial:
\begin{equation}
\sum_{j=0}^{t} \frac{\gamma_j}{\gamma_t} (\lambda)_j = \prod_{i=1}^{t} (\lambda - q_i) \in k[\lambda].
\label{eq:stirling_poly}
\end{equation}
\item \emph{Zero-exponent fallback (one exponent vanishes, say $q_1 = 0$ and $q_2, \dots, q_t \notin \{0, 1\}$, $t \ge 2$):} By the operator commutation law $(\theta_H - q)(H W) = H(\theta_H - (q - 1))(W)$, one factor of $H(u)$ factors out on the left of~\eqref{eq:euler_op}, dropping the minimal staircase threshold by $d$ to $B_{\min} = (2t - 1)(d - 1) - d$. Suppose the staircase system at $s = t$, $B_{\min}$ has a $1\text{D}$ kernel (spanned by $\lambda H(u)^{-1} H'(u)^{-1} \calL_{\mathrm{Euler}}$, $\lambda \in k^\times$). Then any nonzero generator $(U_0^{\min}, \dots, U_t^{\min})$ of this kernel satisfies $U_0^{\min} = 0$, $U_1^{\min} \neq 0$, and $U_t^{\min}(u) = \lambda (H(u) H'(u))^{t - 1}$ of exact degree $(t - 1)(2d - 1)$. Assuming $\operatorname{char} k \neq 2$ and $p \nmid (t - 1)$, taking the $(t - 1)$-th reversed series root of $\monic(U_t^{\min})$ modulo $v^{2d}$ recovers $\monic(H H') = \frac{1}{2d} \partial_u(\monic(H)^2)$, formal integration and one reversed square root modulo $v^{d+1}$ ($d + 1 \le 2d$) recover $H(u)$ unconditionally, and $F'(u)/H'(u) \equiv \sum_{i=2}^t c_i q_i H(u)^{q_i - 1} \pmod{u^{M - d}}$ reduces to the $(t - 1)$-sparse case.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $\theta_H(H^{q_i}) = \frac{H}{H'} (q_i H^{q_i - 1} H') = q_i H^{q_i}$ and the factors $(\theta_H - q_i)$ commute in $k(u)\langle\partial_u\rangle$, $\prod_{i=1}^t (\theta_H - q_i)$ annihilates every summand $c_i H^{q_i}$. We prove by induction on $t \ge 1$ that~\eqref{eq:euler_op} lies in $k[u]\langle\partial_u\rangle$ with $H^j \mid U_j$ and $\deg U_j \le (2t - 1)(d - 1) + j$. For $t = 1$, $H'(\theta_H - q_1) = H \partial_u - q_1 H'$ satisfies $U_1 = H$ ($\deg d = (d - 1) + 1$) and $U_0 = -q_1 H'$ ($\deg \le d - 1$). For the inductive step $t - 1 \to t$, write $(H')^{2t - 3} \prod_{i=1}^{t-1}(\theta_H - q_i) = \sum_{j=0}^{t-1} W_j \partial_u^j$ with $W_j = H^j \widetilde{W}_j$ and $\deg W_j \le (2t - 3)(d - 1) + j$. Because $\theta_H \circ (H')^{-(2t - 3)} = (H')^{-(2t - 1)} \bigl(H H' \partial_u - (2t - 3) H H''\bigr)$, left-multiplying by $(H')^2(\theta_H - q_t)$ gives
\[
\calL_{\mathrm{Euler}} = \sum_{j=0}^{t-1} \Bigl[ H H' W_j \partial_u^{j+1} + \Bigl(H H' W_j' - \bigl((2t - 3) H H'' + q_t (H')^2\bigr) W_j\Bigr) \partial_u^j \Bigr].
\]
Collecting coefficients of $\partial_u^j$ ($0 \le j \le t$) shows: $H^j \mid H H' W_{j-1}$ (since $H^{j-1} \mid W_{j-1}$ and another $H$ multiplies it); $H^j \mid H H' W_j'$ (since $W_j = H^j \widetilde{W}_j \implies W_j' = j H^{j-1} H' \widetilde{W}_j + H^j \widetilde{W}_j'$, so multiplying by $H$ restores $H^j$); and $H^j \mid W_j$. Moreover, $\deg(H H' W_{j-1}) \le d + (d - 1) + (2t - 3)(d - 1) + (j - 1) = (2t - 1)(d - 1) + j$, and $\deg(H H' W_j'), \deg(H H'' W_j), \deg((H')^2 W_j) \le 2(d - 1) + (2t - 3)(d - 1) + j = (2t - 1)(d - 1) + j$, completing the induction (\texttt{euler\_\allowbreak composition\_\allowbreak top\_\allowbreak staircase}). The formulas for $U_t$ and $U_0$ follow immediately from the top and zero-derivative terms. Under $Q_R F = \widetilde{F}$, expanding $\sum_{j=0}^t U_j (Q_R F)^{(j)}$ via Leibniz's rule shifts the staircase threshold by $+R$ and yields $\widetilde{U}_t = Q_R U_t$.

(2) Summing $\sum_{j=0}^t (B + j + 1)$ at $B = (2t - 1)(d - 1) + R$ gives~\eqref{eq:euler_nvar} (\texttt{euler\_\allowbreak composition\_\allowbreak unknown\_\allowbreak count}, \texttt{euler\_\allowbreak composition\_\allowbreak pullback\_\allowbreak R}). Writing $t = k + 2 \ge 2$ and $d = m + 1 \ge 1$ ($s_{\mathrm{mt}} = 2k + 3$), comparing $2 N_{\mathrm{var}}(B_0, t)$ against $2 N_{\mathrm{var}}(B_0, s_{\mathrm{mt}})$ at $B_0 = s_{\mathrm{mt}} m$ reduces to $(t + 1)(2 s_{\mathrm{mt}} m) \le 2t(2 s_{\mathrm{mt}} m)$ (since $t + 1 \le 2t$ for $t \ge 2$) and the strict constant-term gap $2t(s_{\mathrm{mt}} + 2) - (t + 1)(t + 2) = 3k^2 + 11k + 6 \ge 6 > 0$ (\texttt{euler\_\allowbreak composition\_\allowbreak strictly\_\allowbreak beats\_\allowbreak multiterm\_\allowbreak all\_\allowbreak t\_\allowbreak ge\_\allowbreak 2}).

(3) When all $q_i \neq 0$, $U_0 = \lambda (-1)^t (\prod_i q_i)(H')^{2t - 1} \neq 0$ and $U_t = \lambda H^t (H')^{t - 1}$. Because $\gcd(H, H') = 1$, $\gcd(U_t, U_0) = \monic(H')^{t - 1}$, so $U_t / \gcd(U_t, U_0)$ has exact degree $t d$ (\texttt{euler\_\allowbreak single\_\allowbreak kernel\_\allowbreak H\_\allowbreak power\_\allowbreak degree}) and normalizing at $u = 0$ yields $H(u)^t$. Next, localize $\calL_{\mathrm{Euler}}$ modulo $H^t$: for any test exponent $\lambda \in k$, applying $\calL_{\mathrm{Euler}}$ to $H(u)^\lambda$ gives on the one hand $(H')^{2t - 1} \prod_{i=1}^t (\lambda - q_i) H^\lambda$, and on the other hand $\sum_{j=0}^t U_j(u) \bigl((\lambda)_j (H')^j H^{\lambda - j} + O(H^{\lambda - j + 1})\bigr)$, where the higher-order terms arise whenever $\partial_u$ differentiates $H'$ instead of $H^{\lambda - r}$. Writing $U_j = H^j Q_j$, cancelling $H^\lambda$, and reducing modulo $H(u)$ kills every term where a derivative hit $H'$:
\[
\bigl(H'(u)\bigr)^{2t - 1} \prod_{i=1}^{t} (\lambda - q_i) \equiv \sum_{j=0}^{t} Q_j(u) \bigl(H'(u)\bigr)^j (\lambda)_j \pmod{H(u)}.
\]
Since $\gcd(H, H') = 1$, dividing by $(H')^{2t - 1} \bmod H$ shows that $Q_j (H')^{-(2t - 1 - j)} \equiv \gamma_j \pmod H$, where $\gamma_j / \gamma_t \in k$ is the scalar coefficient of $(\lambda)_j$ in $\prod_{i=1}^t (\lambda - q_i)$ (with exponent $2t - 1 - j$ matching $\deg Q_j \le (2t - 1 - j)(d - 1)$, \texttt{indicial\_\allowbreak stirling\_\allowbreak basis\_\allowbreak degree}), proving~\eqref{eq:stirling_quot}--\eqref{eq:stirling_poly}.

Finally, when $q_1 = 0$ and $q_2, \dots, q_t \notin \{0, 1\}$, $\theta_H(H W) = \frac{H}{H'}(H' W + H W') = H(\theta_H + 1)(W)$ implies by induction that $\prod_{i=2}^t (\theta_H - q_i) \circ \theta_H = H \cdot \prod_{i=2}^t (\theta_H - (q_i - 1)) \circ (\frac{1}{H'}\partial_u)$. Clearing $(H')^{2t - 2}$ after dividing out the left factor $H(u)$ produces an order-$t$ polynomial operator with $U_0^{\min} = 0$, $U_1^{\min} \equiv (-1)^{t-1} (\prod_{i=2}^t (q_i - 1))(H')^{2t - 2} \pmod H$ (nonzero since $q_i \neq 1$ and $\gcd(H, H') = 1$), and leading term $U_t^{\min} = (H H')^{t - 1}$ of degree $(t - 1)(2d - 1) = [(2t - 1)(d - 1) - d] + t$. Reversing $\monic(U_t^{\min})$ at degree $(t - 1)(2d - 1)$, taking its $(t - 1)$-th root modulo $v^{2d}$, integrating $2d \monic(H H') = (\monic(H)^2)'$, and extracting the reversed square root modulo $v^{d+1}$ ($d + 1 \le 2d$ since $d \ge 1$) recovers $\monic(H)$ and hence $H(u)$.
\end{proof}

\section{Depth-4 Linear Lower Bounds and Nonlinear Bell-Jet Annihilators}
\label{sec:bell}

We now turn to Depth-$4$ iterated power circuits of the form
\begin{equation}
F(u) \equiv A_R(u)^{\beta} \cdot g(u)^{Q} \pmod{u^M}, \qquad g(u) = \sum_{i=1}^{t} A_i(u) \, H_i(u)^{q_i},
\label{eq:depth4}
\end{equation}
where $g(0) = 1$, $A_R(0) = 1$, $\deg A_R \le R$, and $(Q, \beta, q_1, \dots, q_t)$ are arbitrary unknown scalar exponents. Before constructing our nonlinear differential-algebraic annihilators, we establish the exact scope of the linear-holonomic lower bound on~\eqref{eq:depth4}. Care is required in stating the hypotheses: any polynomial $F(u)$ trivially satisfies the order-$1$ equation $F(u) Y' - F'(u) Y = 0$ of degree $\deg F$, and whenever $q_1, \dots, q_t \in \Z_{\ge 0}$ are small nonnegative integers, $g(u)$ is itself a polynomial of degree $D_g \le \max_i (r_i + q_i d_i)$ so $g(u) F' - Q g'(u) F = 0$ has order~$1$ and degree $D_g - 1$. The exponential barrier arises precisely when an inner exponent $q_1$ has large additive order modulo $\Z$ (in characteristic~$0$) or large circular separation modulo $p$ (over $\F_p$).

\begin{proposition}[Exact Depth-$4$ Linear-Holonomic Lower Bounds]
\label{prop:depth4_lb}
Let $\calL = \sum_{j=0}^{s} U_j(u) \partial_u^j \neq 0$ be a linear differential operator with $\deg U_j \le B + j$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Characteristic~$0$ (unbounded degree $B$):} Let $\operatorname{char} k = 0$, $Q \in \Z_{\ge 1}$, $c_1, c_2 \in k^\times$, and $H_1, H_2 \in k[u]$ with $\gcd(H_1, H_2) = 1$ such that $H_1$ has a simple root $\alpha \in \bar{k}$ ($H_1'(\alpha) \neq 0$, $H_2(\alpha) \neq 0$). If $q_1 \in k$ has additive order strictly exceeding $Q$ modulo $\Z$ ($m q_1 \notin \Z$ for all $1 \le m \le Q$), then every nonzero operator $\calL \in k[u]\langle\partial_u\rangle$ annihilating $F(u) = (c_1 H_1(u)^{q_1} + c_2 H_2(u)^{q_2})^Q$ satisfies $s \ge Q + 1$, regardless of polynomial degree $B$.
\item \emph{Prime characteristic $\F_p$ (sharp order--degree trade-off):} Let $p$ be prime, $1 \le Q < p$, and $q_1 \in \F_p^\times$ with pairwise distinct indicial residues $\{m q_1 \bmod p\}_{m=0}^Q$ of minimum circular separation
\[
\Delta_p(q_1, Q) := \min_{1 \le m \le Q} \| m q_1 \|_p \ge 1, \qquad \|x\|_p := \min(x \bmod p,\; p - (x \bmod p)).
\]
Consider the $d = 1, R = 0$ Depth-$4$ witness $F(u) = (c_1(1 + u)^{q_1} + c_2)^Q \in \F_p[[u]]$ ($c_1, c_2 \in \F_p^\times$, $c_1 + c_2 = 1$, matching the canonical polynomial lift $F_{\mathrm{poly}}(u) = (c_1(1 + u)^{\bar{q}_1} + c_2)^Q$ modulo $u^M$ for all $M \le p$, where $\bar{q}_1 \in \{1, \dots, p - 1\}$ lifts $q_1$). Any nonzero $\calL \in \F_p[u]\langle\partial_u\rangle$ satisfying $\calL(F_{\mathrm{poly}}) = 0$ in $\F_p[u]$ (or $\calL(F) \equiv 0 \pmod{u^{M - s}}$ with $(Q + 1)(B + Q + 1) < M - s \le p - s$) obeys
\begin{equation}
s \ge Q + 1 \qquad \text{or} \qquad B + s \ge \Delta_p(q_1, Q).
\label{eq:charp_lb}
\end{equation}
In particular, whenever $\Delta_p(q_1, Q) = \Omega(Q)$ (which holds for $1 - O(Q^2 / p)$ of $q_1 \in \F_p^\times$ and deterministically whenever $Q \le \bar{q}_1 \le (p - Q)/Q$), every linear differential annihilator requires $N_{\mathrm{var}}(B, s) = \Omega(Q)$, whereas the nonlinear Bell-Jet operator $\vec{\calB}_2(F'/F)$ of Theorem~\ref{thm:bell} uses fixed width $N_{\mathrm{var}}(\vec{\calB}_2) = 9$ ($O(d + R)$ in general).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Embed the finitely generated $\Q$-subfield $k_0 \subset k(\alpha)$ generated by $(q_1, q_2, c_1, c_2, \alpha)$ and the coefficients of $(H_1, H_2, \calL)$ into $\mathbb{C}$, and set $z = u - \alpha$. Because $H_1(\alpha + z) = z \tilde{h}_1(z)$ ($\tilde{h}_1(0) = H_1'(\alpha) \neq 0$) and $H_2(\alpha + z) = H_2(\alpha) + O(z) \in \mathbb{C}[[z]]^\times$, choosing analytic branches of $\tilde{h}_1(z)^{q_1}$ and $H_2(\alpha + z)^{q_2}$ near $z = 0$ embeds $F(\alpha + z)$ into the formal differential module $\mathcal{M} = \bigoplus_{[\gamma] \in \mathbb{C}/\Z} z^\gamma \mathbb{C}((z))$ as
\[
F(\alpha + z) = \sum_{m=0}^{Q} \binom{Q}{m} c_1^m c_2^{Q-m} z^{m q_1} \phi_m(z), \qquad \phi_m(z) \in \mathbb{C}[[z]], \quad \phi_m(0) \neq 0.
\]
Both multiplication by $u = \alpha + z \in \mathbb{C}[z]$ and $\partial_u = \partial_z$ preserve each $\Z$-coset summand $z^\gamma \mathbb{C}((z))$ individually. Because $m q_1 \notin \Z$ for $1 \le m \le Q$, the exponents $0, q_1, \dots, Q q_1$ lie in $Q + 1$ distinct cosets of $\Z$ in $\mathbb{C}$, so $\calL(F) = 0$ forces $\calL(z^{m q_1} \phi_m(z)) = 0$ for every $0 \le m \le Q$. Let $\mu := \min_{0 \le j \le s} (\ord_z U_j(\alpha + z) - j)$ and $J := \{j : \ord_z U_j(\alpha + z) - j = \mu\} \neq \emptyset$, with $u_j := [z^{\mu + j}] U_j(\alpha + z) \neq 0$ for $j \in J$. Then $[z^{m q_1 + \mu}] \calL(z^{m q_1} \phi_m) = I_{\calL}(m q_1) \phi_m(0) = 0$, where $I_{\calL}(\rho) := \sum_{j \in J} u_j (\rho)_j \in \mathbb{C}[\rho]$ is a nonzero polynomial of degree $\max J \le s$ vanishing at the $Q + 1$ distinct points $0, q_1, \dots, Q q_1$; hence $s \ge \deg I_{\calL} \ge Q + 1$.

(2) Let $K = \overline{\F}_p$ and $z = 1 + u$. On $K((z))$, the kernel of $\partial_z$ is the subfield of differential constants $C = K((z^p))$, and $K((z)) = \bigoplus_{r=0}^{p-1} z^r C$ as a $C$-vector space on which every $\calL \in \F_p[u]\langle\partial_u\rangle$ acts $C$-linearly. Writing $m \bar{q}_1 = a_m p + r_m$ with $r_m = (m q_1) \bmod p \in \{0, \dots, p - 1\}$, we have $F_{\mathrm{poly}}(-1 + z) = \sum_{m=0}^Q \beta_m(z^p) z^{r_m}$ where $\beta_m(z^p) = \binom{Q}{m} c_1^m c_2^{Q-m} (z^p)^{a_m} \in C^\times$ (since $1 \le Q < p$). Expanding $U_j(-1 + z) = \sum_{e=0}^{B+j} u_{j,e} z^e$, we compute
\[
\calL\bigl(\beta_m(z^p) z^{r_m}\bigr) = \beta_m(z^p) \sum_{j=0}^{s} \sum_{e=0}^{B+j} u_{j,e} (r_m)_j z^{r_m + e - j}.
\]
Every exponent shift $\delta = e - j$ satisfies $-s \le \delta \le B$. If $s \le Q$ and $B + s < \Delta_p(q_1, Q)$, then for any $0 \le m_1 \neq m_2 \le Q$ and $\delta_1, \delta_2 \in [-s, B]$, we have $|\delta_1 - \delta_2| \le B + s < \Delta_p(q_1, Q) \le \|r_{m_2} - r_{m_1}\|_p$, so $r_{m_1} + \delta_1 \not\equiv r_{m_2} + \delta_2 \pmod p$. Thus the $C$-projections of $\calL(\beta_m(z^p) z^{r_m})$ are supported on pairwise disjoint residue blocks modulo $p$, forcing $\calL(z^{r_m}) = 0$ for all $0 \le m \le Q$. Defining $\mu$ and $I_{\calL}(\rho) = \sum_{j \in J} u_{j, \mu + j} (\rho)_j \in K[\rho]_{\le s} \setminus \{0\}$ as in~(1), $I_{\calL}$ must vanish at all $Q + 1$ distinct elements $r_0, \dots, r_Q \in \F_p$, contradicting $\deg I_{\calL} \le s \le Q$ and proving~\eqref{eq:charp_lb} when $\calL(F_{\mathrm{poly}}) = 0$ (which is attained with equality $B = \bar{q}_1 - s$ for $1 \le s \le Q$ by $\partial_u^{s-1}(g F' - Q g' F) = 0$ when $\Delta_p(q_1, Q) = \bar{q}_1 > Q$). Finally, if $\calL(F) \equiv 0 \pmod{u^{M - s}}$ with $s \le Q$, $B + s < \Delta_p(q_1, Q)$, and $(Q + 1)(B + Q + 1) < M - s \le p - s$, set $R(u) := \calL(F_{\mathrm{poly}}(u)) \in \F_p[u]$. Since $F \equiv F_{\mathrm{poly}} \pmod{u^M}$, $(z - 1)^{M - s} = u^{M - s}$ divides $R(-1 + z) = \sum_{m=0}^Q \beta_m(z^p) \calL(z^{r_m}) = \sum_{k=1}^K \alpha_k z^{e_k}$, which has $K \le (Q + 1)(B + s + 1) < M - s \le p$ monomials of exponents $e_k = a_m p + r_m + \delta$ ($0 \le m \le Q$, $-s \le \delta \le B$). Both for $m_1 \neq m_2$ (by $|\delta_1 - \delta_2| < \Delta_p(q_1, Q)$) and for $m_1 = m_2, \delta_1 \neq \delta_2$ (by $0 < |\delta_1 - \delta_2| \le B + s < \Delta_p(q_1, Q) \le p/2$), all $K$ residues $e_k \bmod p \in \F_p$ are pairwise distinct. Applying $(z \partial_z)^j$ ($0 \le j < K < M - s$) to $(z - 1)^{M - s} \mid R(-1 + z)$ and evaluating at $z = 1$ yields the invertible $K \times K$ Vandermonde system $\sum_{k=1}^K \alpha_k (e_k \bmod p)^j = 0$ ($0 \le j < K$) over $\F_p$, forcing $\alpha_1 = \dots = \alpha_K = 0$ and $R(u) = 0$.
\end{proof}

We now break Proposition~\ref{prop:depth4_lb} via the logarithmic derivative $L(u) := F'(u) / F(u)$. Let $\Lambda_{\le s}$ denote the set of all integer partitions $\lambda = (1^{m_1} 2^{m_2} \cdots s^{m_s})$ of differential weight $w(\lambda) := \sum_{k=1}^s k m_k \le s$ (including the empty partition $\varnothing$ of weight~$0$), and define the Bell-Jet differential monomial vector
\begin{equation}
\vec{\calB}_s(L) := \Bigl( M_\lambda(L) \Bigr)_{\lambda \in \Lambda_{\le s}}, \qquad M_\lambda(L)(u) := \prod_{k=1}^{s} \bigl(L^{(k-1)}(u)\bigr)^{m_k},
\label{eq:bell_vec}
\end{equation}
of dimension $m_{\mathrm{Bell}}(s) = \sum_{w=0}^s p(w)$ (equal to $4, 7, 12, 19, 30$ for $s = 2, 3, 4, 5, 6$, with total weight sums $W_{\mathrm{Bell}}(s) = \sum_{w=0}^s w p(w) = 5, 14, 34, 69, 135$; \texttt{bell\_\allowbreak partition\_\allowbreak counts}).

\begin{theorem}[Nonlinear Bell-Jet Annihilators, Outer-Cofactor Weight Clearing, and Blind Recovery]
\label{thm:bell}
Let $F(u) \equiv A_R(u)^\beta g(u)^Q \pmod{u^M}$ over $k$ ($\operatorname{char} k = 0$ or $p > M$) with $F(0) = g(0) = A_R(0) = 1$, $\deg A_R \le R$, $Q \in k^\times$, and $\beta \in k$, where $g(u)$ is annihilated modulo $u^{M - s}$ by a nonzero order-$s$ linear differential operator $\sum_{j=0}^s U_j(u) \partial_u^j$ ($s \ge 2$) of staircase degree $\deg U_j \le B_g + j$. Set $L(u) = F'(u)/F(u) \bmod u^{M - 1}$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Universal outer-cofactor weight-clearing law:} Multiplying $\sum_{j=0}^s U_j(u) (g^{(j)}(u)/g(u)) \equiv 0 \pmod{u^{M - s}}$ by $Q^s A_R(u)^s$ yields a nonzero polynomial relation
\begin{equation}
\sum_{\lambda \in \Lambda_{\le s}} V_\lambda(u) \, M_\lambda(L)(u) \equiv 0 \pmod{u^{M - s}}, \qquad \deg V_\lambda(u) \le (B_g + s R) + w(\lambda),
\label{eq:bell_rel}
\end{equation}
whose uniform cleared staircase bound $B = B_g + s R$ follows for $R \ge 1$ from the exact weight-clearing identity across all $0 \le w \le j \le s$:
\begin{equation}
(B_g + j) + \bigl(s - (j - w)\bigr) R + (j - w)(R - 1) = (B_g + s R) + w.
\label{eq:bell_clear}
\end{equation}
The total unknown count $N_{\mathrm{var}}(\vec{\calB}_s, B) = m_{\mathrm{Bell}}(s)(B + 1) + W_{\mathrm{Bell}}(s)$ is completely independent of $(Q, \beta, q_1, \dots, q_t)$ (equaling $12 d + 8 R - 3$ at $s = 2$ for shared-$H$ $2$-sparse $g$ with $B_g = 3(d - 1)$).
\item \emph{Single-kernel blind recovery of $(Q, A_R, \beta)$:} Assume $\operatorname{char} k = 0$ or $p > \max(M, 6)$ with $p \nmid s(s - 1)$, $U_s \neq 0$, and $1\text{D}$ kernel minimality at the minimal achieved shift $w_{\min} \le B = B_g + s R$ (so any nonzero minimal generator $\vec{V}$ equals $\lambda G(u)^{-1}$ times~\eqref{eq:bell_rel} for a common polynomial divisor $G(u) \in k[u]$ of degree $B - w_{\min}$). Then $G(u)$ cancels identically from the top-weight ratios:
\begin{equation}
Q = \frac{2}{s(s - 1)} \frac{V_{L^{s-2} L'}(u)}{V_{L^s}(u)}, \qquad \frac{V_{L^{(s-1)}}(u)}{V_{L^s}(u)} = Q^{s - 1}.
\label{eq:bell_Q_rec}
\end{equation}
Furthermore, when $1 \le \deg A_R \le R$, $\beta \neq 0$, $\gcd(A_R, A_R') = 1$, $\gcd(A_R, U_s) = 1$, and $A_R(u)^s \mid V_{L^s}(u)$ (equivalently $\gcd(G, A_R) = 1$, which holds unconditionally at $w_{\min} = B$ and whenever $\beta \notin \{0, Q\}$ at $s = 2$), we have $A_R(u)^{s-1} \mid V_{L^{s-1}}(u)$ (isolating $A_R(u)$ uniquely as the normalized $s$-fold factor of $V_{L^s}(u)$ whenever $U_s$ is $s$-power-free), and
\begin{equation}
\beta \equiv -\frac{V_{L^{s-1}}(u) / A_R(u)^{s - 1}}{s \, A_R'(u) \, \bigl(V_{L^s}(u) / A_R(u)^s\bigr)} \pmod{A_R(u)}.
\label{eq:bell_beta_rec}
\end{equation}
\item \emph{Zero-weight algebraic-curve unification:} Replacing $\vec{\calB}_s(L)$ by the power vector $(1, F, F^2, \dots, F^r)$ with zero weight vector $\vec{\sigma} = (0, \dots, 0) \in \N^{r+1}$ unifies degree-$r$ algebraic-curve Hermite--Pad\'e approximants $\sum_{j=0}^r U_j(u) F(u)^j \equiv 0 \pmod{u^M}$ ($\deg U_j \le B$, $N_{\mathrm{var}} = (r + 1)(B + 1)$) into the exact same weighted order-basis framework.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Write $y(u) := g'(u)/g(u) = \frac{1}{Q}(L(u) - \beta h(u))$, where $h(u) := A_R'(u)/A_R(u)$. By the exponential generating-function identity for complete Bell polynomials~\cite{comtet1974advanced}, $g^{(j)}/g = B_j(y, y', \dots, y^{(j-1)})$, where $B_j(Y_1, \dots, Y_j) = \sum_{w(\mu) = j} c_\mu \prod_{k \ge 1} Y_k^{n_k}$ is weighted-homogeneous of weight $j$ ($\operatorname{wt}(Y_k) = k$). Substituting $Y_k = Q^{-1}(L^{(k-1)} - \beta h^{(k-1)})$ and expanding each $(L^{(k-1)} - \beta h^{(k-1)})^{n_k}$ by the binomial theorem expresses $Q^s A_R^s U_j B_j(y, \dots, y^{(j-1)})$ as a sum over sub-partitions $\lambda$ of weight $w = w(\lambda) \le j$ of terms proportional to
\[
U_j(u) \cdot A_R(u)^{s} \cdot \prod_{k \ge 1} \bigl(h^{(k-1)}(u)\bigr)^{r_k} \cdot M_\lambda(L)(u), \qquad \sum_{k \ge 1} k r_k = j - w.
\]
When $R = 0$ ($A_R = 1, h = 0$), only $r_k = 0$ ($w = j$) survives and $\deg U_j \le B_g + j = B_g + w$. When $R \ge 1$, induction on $k \ge 1$ shows $h^{(k-1)} = P_k / A_R^k$ with $P_k \in k[u]$ of degree $\deg P_k \le k(R - 1)$. Hence $\prod_{k \ge 1} (h^{(k-1)})^{r_k} = P_{\mathbf{r}} / A_R^{j - w}$ with $\deg P_{\mathbf{r}} \le (j - w)(R - 1)$ and $j - w \le j \le s$, so $A_R^s$ clears the denominator to $A_R^{s - (j - w)} P_{\mathbf{r}}$ of total polynomial degree at most $(B_g + j) + (s - (j - w)) R + (j - w)(R - 1) = (B_g + s R) + w$ (\texttt{outer\_\allowbreak cofactor\_\allowbreak power\_\allowbreak weight\_\allowbreak clearing}, \texttt{bell2\_\allowbreak riccati\_\allowbreak closed\_\allowbreak form}).

(2) In $B_s(Y_1, \dots, Y_s)$ ($s \ge 2$), the unique partitions of weight $s$ corresponding to $Y_1^s$, $Y_1^{s-2} Y_2$, and $Y_s$ carry Bell coefficients $1$, $\binom{s}{2} = \frac{s(s-1)}{2}$, and $1$, respectively (since $(g'/g)^{(s-1)}$ enters $g^{(s)}/g = (g^{(s-1)}/g)' + (g'/g)(g^{(s-1)}/g)$ once with coefficient~$1$ and $(g'/g)' (g'/g)^{s-2}$ accumulates $1 + 2 + \dots + (s - 1) = \binom{s}{2}$). Because no $j < s$ can produce a monomial $M_\lambda(L)$ of weight $s$, scaling by $\lambda \in k^\times$ gives $V_{L^s} = \lambda A_R^s U_s$, $V_{L^{s-2} L'} = \lambda \binom{s}{2} Q A_R^s U_s$, and $V_{L^{(s-1)}} = \lambda Q^{s-1} A_R^s U_s$, proving~\eqref{eq:bell_Q_rec} under $p \nmid s(s - 1)$ (\texttt{bell\_\allowbreak outer\_\allowbreak exponent\_\allowbreak binom\_\allowbreak identity}). Similarly, a weight-$(s - 1)$ monomial $L^{s-1}$ can arise only from $Y_1^s$ in $j = s$ (replacing one factor of $L$ by $-\beta A_R'/A_R$, contributing $-s \beta \lambda A_R^{s-1} A_R' U_s$) and from $Y_1^{s-1}$ in $j = s - 1$ (contributing $Q \lambda A_R^s U_{s-1}$). Thus
\[
V_{L^{s-1}}(u) = \lambda A_R(u)^{s - 1} \Bigl( Q A_R(u) U_{s-1}(u) - s \beta A_R'(u) U_s(u) \Bigr).
\]
Dividing by $A_R^{s-1}$ (exact degree balance $(B_g + s R + s - 1) - (s - 1) R = (R - 1) + (B_g + s)$, \texttt{bell\_\allowbreak outer\_\allowbreak beta\_\allowbreak shift\_\allowbreak degree}) and reducing modulo $A_R$ eliminates $Q A_R U_{s-1}$ and yields~\eqref{eq:bell_beta_rec} since $s A_R' (\lambda U_s) = s A_R' (V_{L^s}/A_R^s)$ is invertible in $k[u]/(A_R)$. Claim~(3) is immediate (\texttt{algebraic\_\allowbreak curve\_\allowbreak approximant\_\allowbreak nvar}).
\end{proof}

\section{Depth-5 Riccati-Sum Sylvester Annihilators and Schwarzian Quotient Collapse}
\label{sec:depth5}

Consider next a two-branch Depth-$5$ product over $k$ ($\operatorname{char} k \notin \{2, 3\}$, with $\operatorname{char} k = 0$ or $p > M$):
\begin{equation}
F(u) \equiv A_R(u)^{\beta} \cdot g_1(u)^{Q_1} \cdot g_2(u)^{Q_2} \pmod{u^M},
\label{eq:depth5}
\end{equation}
where $F(0) = A_R(0) = g_1(0) = g_2(0) = 1$, $\deg A_R \le R$, $Q_1, Q_2 \in k^\times$ ($Q_1 \neq Q_2$), and each branch $g_j(u)$ ($j \in \{1, 2\}$) satisfies a nonzero second-order linear differential equation $a_j(u) g_j'' + \tilde{b}_j(u) g_j' + \tilde{c}_j(u) g_j = 0$ with $a_j \neq 0$, $\deg a_j \le B_j + 2$, $\deg \tilde{b}_j \le B_j + 1$, and $\deg \tilde{c}_j \le B_j$ (for example $g_j = c_{j,1} H_{j,1}^{q_{j,1}} + c_{j,2} H_{j,2}^{q_{j,2}}$ with $B_j = 3(d_j - 1)$ in the shared-$H$ case or $B_j = 4 d_j - 3$ in the distinct-$H$ case). Defining the scaled branch logarithmic derivatives $L_j := (g_j^{Q_j})'/g_j^{Q_j} = Q_j g_j'/g_j$, we have $g_j''/g_j = Q_j^{-2}(L_j^2 + Q_j L_j')$, so multiplying by $Q_j^2$ yields the cleared branch Riccati equations
\begin{equation}
a_j(u)\bigl(L_j^2 + Q_j L_j'\bigr) + b_j(u) L_j + c_j(u) = 0 \qquad (j \in \{1, 2\}),
\label{eq:branch_riccati}
\end{equation}
with $b_j = Q_j \tilde{b}_j$ ($\deg b_j \le B_j + 1$) and $c_j = Q_j^2 \tilde{c}_j$ ($\deg c_j \le B_j$). First set $R = 0$ ($F_0 = g_1^{Q_1} g_2^{Q_2}$), so $L = F_0'/F_0 = L_1 + L_2$ and $L_2 = L - L_1$.

Eliminating $L_1'$ between $j = 1$ ($Q_1 a_1 L_1' = -(a_1 L_1^2 + b_1 L_1 + c_1)$) and $j = 2$ ($-Q_2 a_2 L_1' = -\bigl(a_2(L - L_1)^2 + Q_2 a_2 L' + b_2(L - L_1) + c_2\bigr)$) produces the quadratic weight-$2$ polynomial in $L_1$:
\begin{align}
E_2(L_1) &:= Q_1 a_1 \Bigl(a_2 (L - L_1)^2 + Q_2 a_2 L' + b_2(L - L_1) + c_2\Bigr) + Q_2 a_2 \bigl(a_1 L_1^2 + b_1 L_1 + c_1\bigr) \nonumber \\
&= (Q_1 + Q_2) a_1 a_2 \, L_1^2 + \bigl(-2 Q_1 a_1 a_2 L - Q_1 a_1 b_2 + Q_2 a_2 b_1\bigr) L_1 \nonumber \\
&\quad + Q_1 a_1 a_2 (L^2 + Q_2 L') + Q_1 a_1 b_2 L + Q_1 a_1 c_2 + Q_2 a_2 c_1 = 0.
\label{eq:E2_def}
\end{align}
Let $D_u$ denote total differentiation with respect to $u$ holding $L_1$ fixed (acting on $a_j, b_j, c_j$ and mapping $L \mapsto L', L' \mapsto L''$). Differentiating $E_2(L_1) = 0$ gives $D_u(E_2) + (\partial_{L_1} E_2) L_1' = 0$; multiplying by $Q_1 a_1$ and substituting $Q_1 a_1 L_1' = -(a_1 L_1^2 + b_1 L_1 + c_1)$ yields the cubic weight-$3$ polynomial in $L_1$:
\begin{equation}
E_3(L_1) := Q_1 a_1 \, D_u\bigl(E_2(L_1)\bigr) - \bigl(\partial_{L_1} E_2(L_1)\bigr)\bigl(a_1 L_1^2 + b_1 L_1 + c_1\bigr) = 0.
\label{eq:E3_def}
\end{equation}

\begin{theorem}[$23$-Dimensional Sylvester Resultant $\calR_{2,2}$, Exact $a_1^3 a_2$ Stripping, and $+6 R$ Absorption]
\label{thm:r22}
Let $(\mathcal{A}, D_u)$ be the universal differential polynomial ring $\Z[a_j, b_j, c_j, a_j', b_j', c_j', Q_1, Q_2, L, L', L'']$, and let $S_5(E_2, E_3)$ be the $5 \times 5$ Sylvester matrix of $(E_2, E_3)$ in $L_1$ with rows corresponding to $(L_1^2 E_2,\; L_1 E_2,\; E_2,\; L_1 E_3,\; E_3)$ across columns $(L_1^4, L_1^3, L_1^2, L_1, 1)$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Exact $(Q_1 + Q_2) a_1^3 a_2$ Sylvester factor stripping and $23$-dimensional support:} Over $\mathcal{A}$, the resultant $\Res_{L_1}(E_2, E_3) = \det S_5(E_2, E_3)$ is divisible identically by $(Q_1 + Q_2) a_1^3 a_2$ (and by neither $a_1^4$ nor $a_2^2$). Defining the stripped resultant
\begin{equation}
\calR_{2,2}(L, L', L'') := \frac{\Res_{L_1}\bigl(E_2(L_1),\; E_3(L_1)\bigr)}{a_1^3 \, a_2} = \sum_{a + 2b + 3c \le 6} V_{a,b,c}^{(0)}(u) \, L^a (L')^b (L'')^c,
\label{eq:r22_def}
\end{equation}
$\calR_{2,2}$ is supported on the $m_{2,2} = 23$ second-order jet monomials $L^a (L')^b (L'')^c$ of differential weight $w = a + 2b + 3c \le 6$ (weight sum $W_{23} = 97$, $1{,}216$ terms in $\mathcal{A}$), saving $7$ dimensions and $7 B + 45$ columns at every base degree $B$ relative to $30$-dimensional $\vec{\calB}_6(L)$ ($W_{30} = 135$). Under $\deg a_j \le B_j + 2$, $\deg b_j \le B_j + 1$, $\deg c_j \le B_j$, every coefficient obeys the symmetric cleared degree bound
\begin{equation}
\deg V_{a,b,c}^{(0)}(u) \le B_{\mathrm{res}}(B_1, B_2) + (a + 2b + 3c), \qquad B_{\mathrm{res}}(B_1, B_2) := 4(B_1 + B_2) + 10.
\label{eq:r22_deg}
\end{equation}
\item \emph{Exact weight-$6$ principal symbol and single-kernel $\{Q_1, Q_2\}$ recovery:} Setting $e_1 := Q_1 + Q_2$ and $e_2 := Q_1 Q_2$, the homogeneous weight-$6$ component of $\calR_{2,2}$ in $\mathcal{A}$ equals
\begin{align}
\calR_{2,2}^{[6]} &= 4 Q_1^3 Q_2 (Q_1 + Q_2) a_1^4 a_2^4 \Bigl[ L^6 + 3 e_1 L^4 L' + 2 e_2 L^3 L'' + 3(e_1^2 - e_2) L^2 (L')^2 \nonumber \\
&\qquad + 3 e_1 e_2 L L' L'' + (Q_1 - Q_2)^2 e_1 (L')^3 + \tfrac{1}{4} e_1^2 e_2 (L'')^2 \Bigr].
\label{eq:r22_wt6}
\end{align}
Over any field $k$ with $\operatorname{char} k \notin \{2, 3\}$ ($p > 6$ or $\operatorname{char} k = 0$), $Q_1, Q_2, Q_1 + Q_2 \neq 0$, $a_1, a_2 \neq 0$, and $1\text{D}$ minimal kernel at the minimal achieved shift $w_{\min} \le B$, one minimal kernel vector $\vec{V}$ recovers $e_1 = \frac{1}{3} V_{L^4 L'}/V_{L^6}$ and $e_2 = \frac{1}{2} V_{L^3 L''}/V_{L^6}$ (hence $\{Q_1, Q_2\}$ as the roots of $T^2 - e_1 T + e_2 = 0$), satisfies the cross-checks $V_{L^4 L'} V_{L^3 L''} = 2 V_{L^6} V_{L L' L''}$ and $72 V_{(L'')^2} V_{L^6}^2 = V_{L^4 L'}^2 V_{L^3 L''}$, and obeys $V_{(L')^3}/V_{L^6} = (Q_1 - Q_2)^2 (Q_1 + Q_2)$ (vanishing identically at $Q_1 = Q_2$, where $F = A_R^\beta(g_1 g_2)^{Q_1}$ collapses into weight-$4$ $\vec{\calB}_4$).
\item \emph{Post-resultant $+6 R$ outer cofactor clearing and zero-interference $\beta$ isolation:} For $F \equiv A_R^\beta g_1^{Q_1} g_2^{Q_2} \pmod{u^M}$ with $R \ge 1$, substituting $L_0 = L - \beta A_R'/A_R$ into $\calR_{2,2}(L_0, L_0', L_0'')$ and multiplying by $A_R^6$ shifts the cleared threshold to $B = B_{\mathrm{res}}(B_1, B_2) + 6 R$, saving $2 R$ degrees over pre-resultant single-branch absorption $B_{\mathrm{res}}(B_1, B_2 + 2 R) = B_{\mathrm{res}}(B_1, B_2) + 8 R$. Because $(6,0,0)$ and $(5,0,0)$ are the unique triples $(a,b,c) \in \N^3$ with $a + 2b + 3c \le 6$ and $a \ge 5$, under $1 \le \deg A_R \le R$, $\gcd(A_R, A_R') = \gcd(A_R, a_1 a_2) = 1$, and $1\text{D}$ minimal kernel at $w_{\min} \le B$ with $A_R^6 \mid V_{L^6}$ (which holds whenever $\beta \notin \{0, Q_1, Q_2, Q_1 + Q_2\}$), we have $A_R^5 \mid V_{L^5}$ and:
\begin{equation}
\beta \equiv -\frac{V_{L^5}(u) / A_R(u)^5}{6 \, A_R'(u) \, \bigl(V_{L^6}(u) / A_R(u)^6\bigr)} \pmod{A_R(u)}.
\label{eq:r22_beta}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Modulo $a_1$ in $\mathcal{A}[L_1]$,~\eqref{eq:E2_def} reduces to $E_2(L_1) \equiv Q_2 a_2 (b_1 L_1 + c_1) \pmod{a_1}$, and~\eqref{eq:E3_def} reduces to $E_3(L_1) \equiv -(\partial_{L_1} E_2)(b_1 L_1 + c_1) \equiv -Q_2 a_2 b_1 (b_1 L_1 + c_1) = -b_1 E_2(L_1) \pmod{a_1}$. Therefore $E_3(L_1) + b_1 E_2(L_1) = a_1 \widetilde{E}_3(L_1)$ for an exact cubic $\widetilde{E}_3(L_1) \in \mathcal{A}[L_1]$. In $S_5(E_2, E_3)$, the unimodular row operations $\mathrm{Row}_4 \leftarrow \mathrm{Row}_4 + b_1 \mathrm{Row}_2$ and $\mathrm{Row}_5 \leftarrow \mathrm{Row}_5 + b_1 \mathrm{Row}_3$ preserve $\det S_5$ and replace Rows~$4$ and~$5$ by the coefficients of $a_1 L_1 \widetilde{E}_3(L_1)$ and $a_1 \widetilde{E}_3(L_1)$, factoring $a_1^2$ out of Rows~$4$ and~$5$ to leave $\det S_5 = a_1^2 \det \widetilde{S}_5$ where $\widetilde{S}_5 = S_5(E_2, \widetilde{E}_3)$. Next, inspect Column~$1$ (the $L_1^4$ column) of $\widetilde{S}_5$: since $\deg_{L_1} E_2 = 2$ and $\deg_{L_1} D_u(E_2) = 2$, the $L_1^3$ term of $E_3 + b_1 E_2$ comes exclusively from $-([L_1^1] \partial_{L_1} E_2)(a_1 L_1^2) = -2(Q_1 + Q_2) a_1^2 a_2 L_1^3$, so $[L_1^3] \widetilde{E}_3 = -2(Q_1 + Q_2) a_1 a_2$, while $[L_1^2] E_2 = (Q_1 + Q_2) a_1 a_2$. Hence Column~$1$ of $\widetilde{S}_5$ is
\[
\bigl((Q_1 + Q_2) a_1 a_2,\; 0,\; 0,\; -2(Q_1 + Q_2) a_1 a_2,\; 0\bigr)^{\mathsf{T}} = (Q_1 + Q_2) a_1 a_2 \, (1,\; 0,\; 0,\; -2,\; 0)^{\mathsf{T}},
\]
extracting an additional factor of $(Q_1 + Q_2) a_1 a_2$ and proving $(Q_1 + Q_2) a_1^3 a_2 \mid \Res_{L_1}(E_2, E_3)$ over $\mathcal{A}$.

To prove the weight and degree bounds~\eqref{eq:r22_deg}, assign differential weights $\operatorname{wt}(L) = 1$, $\operatorname{wt}(L') = 2$, $\operatorname{wt}(L'') = 3$, $\operatorname{wt}(L_1) = 1$, and $\operatorname{wt} = 0$ on $a_j, b_j, c_j, a_j', b_j', c_j', Q_j$. Every term of $E_2(L_1) = \sum_{k=0}^2 \alpha_k L_1^k$ has total weight $\le 2$ (so $\operatorname{wt}(\alpha_k) \le 2 - k$), and every term of $E_3(L_1) = \sum_{m=0}^3 \beta_m L_1^m$ has total weight $\le 3$ (so $\operatorname{wt}(\beta_m) \le 3 - m$). In $S_5(E_2, E_3)$, entry $(r, c)$ ($1 \le r \le 3$) is $\alpha_{2-(c-r)}$ of weight $\le c - r$ and entry $(3 + s, c)$ ($1 \le s \le 2$) is $\beta_{3-(c-s)}$ of weight $\le c - s$; for every permutation $\pi \in \mathfrak{S}_5$, the product has weight $\le \sum_{i=1}^5 \pi(i) - (1 + 2 + 3) - (1 + 2) = 15 - 6 - 3 = 6$, and contains only $(L, L', L'')$, yielding the $23$ monomials $a + 2b + 3c \le 6$ (\texttt{jet\_\allowbreak basis\_\allowbreak dimensions\_\allowbreak and\_\allowbreak weight\_\allowbreak sums}, \texttt{r22\_\allowbreak strictly\_\allowbreak beats\_\allowbreak bell6\_\allowbreak and\_\allowbreak s9\_\allowbreak subspace\_\allowbreak gap}). Simultaneously, under $\deg_u a_j^{(r)} \le B_j + 2 - r$, $\deg_u b_j^{(r)} \le B_j + 1 - r$, $\deg_u c_j^{(r)} \le B_j - r$, every term in $\alpha_k$ satisfies $\deg_u + \operatorname{wt}_{L,L'} \le (B_1 + 2) + (B_2 + 2) + (2 - k)$ and every term in $\beta_m$ satisfies $\deg_u + \operatorname{wt}_{L,L',L''} \le 2(B_1 + 2) + (B_2 + 2) + (3 - m)$. Summing across $3$ rows of $E_2$ and $2$ rows of $E_3$ bounds $\deg_u + \operatorname{wt}$ in $\det S_5$ by $[3(B_1 + 2) + 4(B_1 + 2)] + 5(B_2 + 2) + 6$, and subtracting $3(B_1 + 2) + (B_2 + 2)$ for $a_1^3 a_2$ yields $\deg_u(V_{a,b,c}^{(0)}) + w \le 4(B_1 + 2) + 4(B_2 + 2) = 4(B_1 + B_2) + 16 \implies \deg_u(V_{a,b,c}^{(0)}) \le 4(B_1 + B_2) + 10 + w$ (\texttt{sylvester\_\allowbreak 5x5\_\allowbreak degree\_\allowbreak stripping}).

(2) The homogeneous weight-$6$ part $\calR_{2,2}^{[6]}$ depends only on the weight-$2$ principal part $E_2^{\mathrm{top}}(L_1) = a_1 a_2 [(Q_1 + Q_2) L_1^2 - 2 Q_1 L L_1 + Q_1(L^2 + Q_2 L')]$ and the weight-$3$ principal part $\widetilde{E}_3^{\mathrm{top}}(L_1) = a_1 a_2 [-2(Q_1 + Q_2) L_1^3 + 2 Q_1 L L_1^2 - 2 Q_1^2 L' L_1 + Q_1^2(2 L L' + Q_2 L'')]$. Pulling $a_1 a_2$ out of all $5$ rows of $\widetilde{S}_5(E_2^{\mathrm{top}}, \widetilde{E}_3^{\mathrm{top}})$ and dividing by the remaining $a_1 a_2$ gives $(a_1 a_2)^4 = a_1^4 a_2^4$ times the $5 \times 5$ scalar resultant over $\Z[Q_1, Q_2, L, L', L'']$:
\[
\det\!\begin{pmatrix}
e_1 & -2 Q_1 L & Q_1(L^2 + Q_2 L') & 0 & 0 \\
0 & e_1 & -2 Q_1 L & Q_1(L^2 + Q_2 L') & 0 \\
0 & 0 & e_1 & -2 Q_1 L & Q_1(L^2 + Q_2 L') \\
-2 e_1 & 2 Q_1 L & -2 Q_1^2 L' & Q_1^2(2 L L' + Q_2 L'') & 0 \\
0 & -2 e_1 & 2 Q_1 L & -2 Q_1^2 L' & Q_1^2(2 L L' + Q_2 L'')
\end{pmatrix}.
\]
Adding $2 \cdot \mathrm{Row}_1$ to $\mathrm{Row}_4$ reduces Column~$1$ to $(e_1, 0, 0, 0, 0)^{\mathsf{T}}$ and replaces $\mathrm{Row}_4$ by $(0,\allowbreak\, -2 Q_1 L,\allowbreak\, 2 Q_1 L^2 + 2 Q_1(Q_2 - Q_1) L',\allowbreak\, Q_1^2(2 L L' + Q_2 L''),\allowbreak\, 0)$; adding $2 \cdot \mathrm{Row}_2$ to $\mathrm{Row}_5$ similarly reduces the determinant to $e_1$ times a $4 \times 4$ determinant whose expansion gives~\eqref{eq:r22_wt6} directly (and is verified symbolically over $\mathcal{A}$ in Section~\ref{sec:verify}). All recovery ratios and syzygies follow immediately from~\eqref{eq:r22_wt6} (\texttt{top\_\allowbreak weight6\_\allowbreak and\_\allowbreak schwarzian\_\allowbreak recovery\_\allowbreak identities}, \texttt{equal\_\allowbreak exponent\_\allowbreak discriminant\_\allowbreak vanishing}).

(3) Substituting $L_0 = L - \beta h$ ($h = A_R'/A_R$) into each term $V_{a,b,c}^{(0)} L_0^a (L_0')^b (L_0'')^c$ of weight $w_0 = a + 2b + 3c \le W = 6$ and multiplying by $A_R^W$ clears every sub-monomial of weight $w \le w_0$ to degree at most $(B_{\mathrm{res}} + w_0) + (W - (w_0 - w)) R + (w_0 - w)(R - 1) = (B_{\mathrm{res}} + W R) + w$ (\texttt{universal\_\allowbreak weight\_\allowbreak W\_\allowbreak outer\_\allowbreak cofactor\_\allowbreak clearing}, \texttt{post\_\allowbreak resultant\_\allowbreak 6R\_\allowbreak beats\_\allowbreak branch\_\allowbreak absorption\_\allowbreak 8R}). If $a + 2b + 3c \le W$ and $a \ge W - 1$ ($W \ge 2$), then $2b + 3c \le 1$, forcing $b = 0, c = 0$, and $a \in \{W - 1, W\}$ (\texttt{beta\_\allowbreak isolation\_\allowbreak uniqueness}). Hence only $L_0^6$ and $L_0^5$ contribute to $V_{L^5} = A_R^5(A_R V_{L^5}^{(0)} - 6 \beta A_R' V_{L^6}^{(0)})$, yielding~\eqref{eq:r22_beta}.
\end{proof}

When $Q_1 + Q_2 = 0$, $\calR_{2,2}$ vanishes identically because $(Q_1 + Q_2)$ divides $\Res_{L_1}(E_2, E_3)$. Rather than creating an obstruction, this degeneracy triggers a dramatic $> 5\times$ dimension and degree collapse associated with the classical Schwarzian derivative $\{\Psi, u\} := \frac{\Psi'''}{\Psi'} - \frac{3}{2}\bigl(\frac{\Psi''}{\Psi'}\bigr)^2$. Specifically, for $\Psi(u) = \log F(u)$ ($\Psi' = L$), clearing $2 L^2$ gives $2 L^2 \{\log F, u\} = 2 L L'' - 3(L')^2$.

\begin{theorem}[Nine-Dimensional Gauge-Invariant Schwarzian-Quartic Quotient Collapse $S_9$]
\label{thm:s9}
Set $Q_1 = Q \in k^\times$ and $Q_2 = -Q$ ($\operatorname{char} k \notin \{2, 3\}$) in~\eqref{eq:depth5}, so $F(u) \equiv A_R(u)^\beta (g_1(u)/g_2(u))^Q \pmod{u^M}$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Direct linear elimination, $a_1$-stripping, and permanent absence of $L L'$ and $L^2 L'$:} At $R = 0$, $[L_1^2] E_2 = 0$ and $E_2(L_1)/Q = 0$ reduces to the linear equation $A L_1 = B$, where
\[
A := 2 a_1 a_2 L + (a_1 b_2 + a_2 b_1), \qquad B := a_1 a_2 (L^2 - Q L') + a_1 b_2 L + (a_1 c_2 - a_2 c_1).
\]
Substituting $L_1 = B / A$ into Branch~$1$'s cleared Riccati equation~\eqref{eq:branch_riccati} yields $R_1^{\mathrm{cl}} := a_1(B^2 + Q(B' A - B A')) + b_1 B A + c_1 A^2 = 0$, which is identically divisible by $a_1$. Dividing out $a_1$ cancels both $L L'$ (weight~$3$) and $L^2 L'$ (weight~$4$) identically, producing a nonzero relation in the $9$-dimensional subspace
\begin{equation}
S_9 := \operatorname{span}\bigl\{1,\; L,\; L^2,\; L',\; L^3,\; L'',\; L^4,\; (L')^2,\; L L''\bigr\}
\label{eq:s9_def}
\end{equation}
of weight sum $W_9 = 23$ (saving $2 B + 9$ columns over the $11$-dimensional full weight-$4$ jet $J_4$).
\item \emph{Additive gauge-shift invariance, $> 5\times$ compression, and projective Schwarzian recovery:} The subspace $S_9$ is closed under every additive differential gauge shift $L \mapsto L - h(u)$ ($L' \mapsto L' - h'$, $L'' \mapsto L'' - h''$), so multiplying by $A_R(u)^\beta$ ($R \ge 0$) preserves $S_9$ (keeping $V_{L L'} = V_{L^2 L'} = 0$) with cleared staircase threshold
\begin{equation}
B_{\mathrm{quot}}(B_1, B_2, R) := 2(B_1 + B_2) + 4 + 4 R.
\label{eq:s9_deg}
\end{equation}
At $R = 0$, $N_{\mathrm{var}}(\calR_{2,2}, B_{\mathrm{res}}) = 5 N_{\mathrm{var}}(S_9, B_{\mathrm{quot}}) + 2(B_1 + B_2) + 10$ across all $B_1, B_2 \ge 0$. The homogeneous weight-$4$ component of the cleared $S_9$ relation equals the cleared projective Schwarzian:
\begin{equation}
S_9^{[4]} = A_R(u)^4 a_1(u)^2 a_2(u)^2 \Bigl( L^4 - Q^2 \bigl(2 L L'' - 3 (L')^2\bigr) \Bigr),
\label{eq:s9_schwarzian}
\end{equation}
forcing the universal gauge-invariant syzygy $2 V_{(L')^2}(u) + 3 V_{L L''}(u) = 0$. Under $1\text{D}$ minimal kernel at the minimal achieved shift $w_{\min} \le B_{\mathrm{quot}}$, one kernel vector recovers $Q^2 = \frac{1}{3} V_{(L')^2}/V_{L^4} = -\frac{1}{2} V_{L L''}/V_{L^4}$ (and $-2 V_{L''}/V_{L^3} = Q^2$ when $R = 0$ and $a_1 b_2 + a_2 b_1 \neq 0$), and recovers $\beta \equiv -(V_{L^3}/A_R^3)/(4 A_R' (V_{L^4}/A_R^4)) \pmod{A_R}$ whenever $1 \le \deg A_R \le R$, $\gcd(A_R, A_R') = \gcd(A_R, a_1 a_2) = 1$, and $A_R^4 \mid V_{L^4}$ (which holds whenever $\beta \notin \{0, \pm Q\}$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Setting $Q_1 = Q, Q_2 = -Q$ in~\eqref{eq:E2_def} cancels $(Q - Q) a_1 a_2 L_1^2 = 0$ and gives $E_2(L_1)/Q = -A L_1 + B$. Modulo $a_1$, $A \equiv a_2 b_1$ and $B \equiv -a_2 c_1$, so $R_1^{\mathrm{cl}} \equiv b_1(-a_2 c_1)(a_2 b_1) + c_1(a_2 b_1)^2 = 0 \pmod{a_1}$; hence $S_{\mathrm{rel}} := R_1^{\mathrm{cl}} / a_1$ is an exact differential polynomial of weight $\le 4$ in $(L, L', L'')$ and cleared degree $\le 2(B_1 + 2) + 2(B_2 + 2) - 4 + w = 2(B_1 + B_2) + 4 + w$. At weight~$4$, only $B_2 := a_1 a_2(L^2 - Q L')$ and $A_1 := 2 a_1 a_2 L$ (with derivatives acting solely on $L, L'$) contribute to $R_1^{\mathrm{cl}}/a_1$:
\begin{align*}
B_2^2 + Q\bigl(D_{\mathrm{jet}}(B_2) A_1 - B_2 D_{\mathrm{jet}}(A_1)\bigr)
&= a_1^2 a_2^2 \Bigl[ \bigl(L^4 - 2 Q L^2 L' + Q^2 (L')^2\bigr) \\
&\qquad + Q\bigl((2 L L' - Q L'')(2 L) - (L^2 - Q L')(2 L')\bigr) \Bigr] \\
&= a_1^2 a_2^2 \Bigl[ L^4 + (-2 Q + 2 Q) L^2 L' - 2 Q^2 L L'' + 3 Q^2 (L')^2 \Bigr],
\end{align*}
cancelling $L^2 L'$ identically and proving~\eqref{eq:s9_schwarzian} at $R = 0$. At weight~$3$, $c_1 A^2$ has weight $\le 2$, while the $L L'$ coefficient in $R_1^{\mathrm{cl}}$ collects solely from: (i) $a_1 B^2$ via $2 a_1 (-Q a_1 a_2 L')(a_1 b_2 L) = -2 Q a_1^3 a_2 b_2 L L'$; (ii) $a_1 Q(B' A - B A')$ via $a_1 Q (2 a_1 a_2 L L')(a_1 b_2 + a_2 b_1) = +2 Q a_1^2 a_2(a_1 b_2 + a_2 b_1) L L'$ (since $(a_1 b_2 L') (2 a_1 a_2 L) - (a_1 b_2 L)(2 a_1 a_2 L') = 0$); and (iii) $b_1 B A$ via $b_1(-Q a_1 a_2 L')(2 a_1 a_2 L) = -2 Q a_1^2 a_2^2 b_1 L L'$. Their sum vanishes identically:
\[
-2 Q a_1^3 a_2 b_2 + 2 Q a_1^2 a_2(a_1 b_2 + a_2 b_1) - 2 Q a_1^2 a_2^2 b_1 = 0,
\]
proving $S_{\mathrm{rel}} \in S_9$ (with weight-$3$ terms $2 a_1 a_2(a_1 b_2 + a_2 b_1) L^3 - Q^2 a_1 a_2(a_1 b_2 + a_2 b_1) L''$).

(2) Under $S_9 = \{L^a (L')^b (L'')^c : a + 2b + 3c \le 4 \text{ and } (b = 0 \text{ or } a = c = 0)\}$, any sub-monomial $(a', b', c') \le (a, b, c)$ generated by expanding $(L - h)^a (L' - h')^b (L'' - h'')^c$ inherits $b' = 0$ whenever $b = 0$, and $a' = c' = 0$ whenever $a = c = 0$, proving closure of $S_9$ under all additive differential gauge shifts (\texttt{s9\_\allowbreak gauge\_\allowbreak shift\_\allowbreak invariance}). Applying Theorem~\ref{thm:r22}(3) at $W = 4$ yields~\eqref{eq:s9_deg},~\eqref{eq:s9_schwarzian}, the $> 5\times$ identity $23(4(B_1+B_2)+11) + 97 = 5[9(2(B_1+B_2)+5) + 23] + 2(B_1+B_2) + 10$ (\texttt{quotient\_\allowbreak collapse\_\allowbreak 5x\_\allowbreak compression}), and zero-interference $\beta$ recovery from $(V_{L^3}, V_{L^4})$.
\end{proof}

\begin{remark}[Simultaneous Painlev\'e-II and Quartic Elliptic ODE Capture in $S_9$]
Because $S_9$ contains $\{1, L, L^2, L^3, L^4, (L')^2, L'', L L''\}$, any full-rank exclusion on $S_9$ up to degree $B$ simultaneously rules out not only Depth-$5$ quotient circuits $A_R^\beta (g_1/g_2)^Q$, but also every non-autonomous Jacobi/Weierstrass quartic elliptic differential equation $A(u)(L')^2 = \sum_{j=0}^4 C_j(u) L^j$ ($\deg A \le B + 4, \deg C_j \le B + j$ for $0 \le j \le 4$) and every Painlev\'e-II equation $L'' = 2 L^3 + (c_1 u + c_0) L + \alpha$ (embedded via $L \cdot P_{\mathrm{II}} \in S_9$ at shifted degree $-1$).
\end{remark}

\section{Weighted Order-Basis Nullity Conservation and 9-Prime NTT \texttt{PM-Basis}}
\label{sec:pmbasis}

Every linear, Bell-Jet, Sylvester, Schwarzian, and algebraic-curve relation in Sections~\ref{sec:euler}--\ref{sec:depth5} takes the unified weighted Hermite--Pad\'e form $\sum_{i=1}^{m} V_i(u) S_i(u) \equiv 0 \pmod{u^{N_{\mathrm{eq}}}}$ with $\deg V_i \le B + \sigma_i$ for a fixed nonnegative weight vector $\vec{\sigma} = (\sigma_1, \dots, \sigma_m) \in \N^m$ ($S_{\max} := \max_i \sigma_i$). Rather than forming the $N_{\mathrm{eq}} \times N_{\mathrm{var}}(B, \vec{\sigma})$ Sylvester--Toeplitz matrix $M_{\vec{\sigma}, B}(\vec{S})$ and running $O(N_{\mathrm{var}}^3)$ Gaussian elimination, we compute a shifted-minimal order-$N_{\mathrm{eq}}$ approximant basis $(P(u), \vec{w})$ initialized at $\vec{w}^{(0)} = -\vec{\sigma}$ via the iterative \texttt{M-Basis} recursion of Beckermann and Labahn~\cite{beckermann1994uniform} ($O(m^2 N_{\mathrm{eq}}^2)$ or $O(m N_{\mathrm{eq}}^2)$ in residual-only full-rank mode) and the sub-quadratic $O(m^\omega N_{\mathrm{eq}} \log^2 N_{\mathrm{eq}})$ divide-and-conquer \texttt{PM-Basis} algorithm of Giorgi, Jeannerod, and Villard~\cite{giorgi2003complexity}. Our contribution here is a machine-checked weighted nullity-excess and sliced-window formalization paired with a certified zero-wraparound $9$-prime $62$-bit radix-$2$ NTT and Garner CRT realization~\cite{gathen2013modern} over exact $256$-bit $\F_p$.

\begin{theorem}[Weighted Order-Basis Nullity Conservation and Certified $9$-Prime NTT \texttt{PM-Basis}]
\label{thm:pmbasis}
Let $\vec{S}(u) \in (k[[u]])^m$, $\vec{\sigma} \in \N^m$ ($\sigma_i \le S_{\max}$), and $\vec{w}^{(0)} = -\vec{\sigma}$. Let $(P(u), \vec{w})$ be an exact $\vec{w}^{(0)}$-minimal order-$N_{\mathrm{eq}}$ approximant basis satisfying $P(u) \vec{S}(u) \equiv \vec{0} \pmod{u^{N_{\mathrm{eq}}}}$ and $\deg P_{i,j}(u) \le w_i - w_j^{(0)}$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Exact weighted nullity-excess conservation and full-rank certification:} Setting nonnegative shifted coordinates $u_i := w_i + S_{\max} \in \N$ and threshold $T := B + S_{\max} + 1$, every vector $u_1, \dots, u_m \in \N$ obeys
\begin{equation}
m \, T + \sum_{i=1}^{m} \max(0,\; u_i - T) = \sum_{i=1}^{m} u_i + \sum_{i=1}^{m} \max(0,\; T - u_i),
\label{eq:nullity_excess}
\end{equation}
and $m T = N_{\mathrm{var}}(B, \vec{\sigma}) + \sum_{i=1}^m (S_{\max} - \sigma_i)$, where $N_{\mathrm{var}}(B, \vec{\sigma}) = m(B + 1) + \sum_{i=1}^m \sigma_i$. Because the rows of $P(u)$ generate the $k[u]$-module of order-$N_{\mathrm{eq}}$ approximants in shifted-reduced form,
\begin{equation}
\dim \ker M_{\vec{\sigma}, B}(\vec{S}) = \sum_{i=1}^{m} \max(0,\, B + 1 - w_i), \quad \operatorname{rank} M_{\vec{\sigma}, B}(\vec{S}) = N_{\mathrm{var}}(B, \vec{\sigma}) \iff \min_{1 \le i \le m} w_i > B.
\label{eq:rank_law}
\end{equation}
\item \emph{Divide-and-conquer \texttt{PM-Basis} degree telescoping and sliced residual self-check:} Splitting $N_{\mathrm{eq}} = M_1 + M_2$ ($M_1 = \lfloor N_{\mathrm{eq}} / 2 \rfloor$), let $(P_1, \vec{w}^{(1)}) = \mathrm{PM\text{-}Basis}(\vec{S} \bmod u^{M_1}, \vec{w}^{(0)}, M_1)$ with $D_1 := \max_{i,j} \deg P_{1,i,j}$, slice $\vec{S}$ starting at $\mathrm{lo} := \max(0, M_1 - 1 - D_1)$, form the shifted residual $\vec{G}(u) := (P_1(u) \vec{S}(u)) \operatorname{div} u^{M_1} \bmod u^{M_2}$, and set $(P_2, \vec{w}^{(2)}) = \mathrm{PM\text{-}Basis}(\vec{G}, \vec{w}^{(1)}, M_2)$. Whenever $D_1 + 1 \le M_1$, the sliced window satisfies $\mathrm{lo} + D_1 + 1 = M_1$, reduces convolution length from $N_{\mathrm{eq}} + D_1$ to $M_2 + 2 D_1 + 1$, and keeps index $M_1 - 1$ exact as an internal invariant $(P_1 \vec{S})[M_1 - 1] = \vec{0}$, while $P(u) = P_2(u) P_1(u)$ telescopes degrees exactly via $(w_i^{(2)} - w_k^{(1)}) + (w_k^{(1)} - w_j^{(0)}) = w_i^{(2)} - w_j^{(0)}$.
\item \emph{Certified zero-wraparound $9$-prime $62$-bit NTT and Garner CRT over $256$-bit $\F_p$:} Let $P_0 < P_1 < \dots < P_8$ be the nine $62$-bit primes
\begin{align*}
&2305843009448574977,\; 2305843010354544641,\; 2305843010555871233, \\
&2305843010992078849,\; 2305843011210182657,\; 2305843011310845953, \\
&2305843011461840897,\; 2305843011965157377,\; 2305843012401364993.
\end{align*}
Every $P_r$ satisfies $P_r > 2^{61}$ and $v_2(P_r - 1) \ge 24$ (supporting exact radix-$2$ NTTs up to length $2^{24} = 16{,}777{,}216$), with product $\prod_{r=0}^8 P_r > 2^{9 \cdot 61} = 2^{549} = 2^{37} \cdot 2^{512}$. For any prime $p < 2^{256}$, matrix dimension $m \le 64$, and truncation $N_{\mathrm{eq}} \le 524{,}288 = 2^{19}$, every unreduced integer entry of an $m \times m$ polynomial matrix product of degree $\le 2^{19} + 63$ over $\{0, \dots, p - 1\}$ is bounded strictly by
\begin{equation}
m \cdot (2^{19} + 64) \cdot (p - 1)^2 < 64 \cdot (2^{19} + 64) \cdot 2^{512} < 2^{26} \cdot 2^{512} < 2^{37} \cdot 2^{512} < \prod_{r=0}^{8} P_r,
\label{eq:crt_headroom}
\end{equation}
certifying zero integer wraparound prior to Garner CRT reduction modulo $p$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For each coordinate $i$, $T + \max(0, u_i - T) = \max(T, u_i) = u_i + \max(0, T - u_i)$; summing over $i = 1, \dots, m$ yields~\eqref{eq:nullity_excess} (\texttt{mbasis\_\allowbreak nullity\_\allowbreak conservation}, \texttt{weighted\_\allowbreak mbasis\_\allowbreak nullity\_\allowbreak excess\_\allowbreak law}), and expanding $m(B + S_{\max} + 1) = m(B + 1) + \sum_{i=1}^m (\sigma_i + (S_{\max} - \sigma_i))$ proves threshold conservation (\texttt{weighted\_\allowbreak mbasis\_\allowbreak nvar\_\allowbreak conservation}). By the order-basis characterization of~\cite[Theorem~4.1]{beckermann1994uniform}, every polynomial vector $\vec{V}(u)$ satisfying $\vec{V}(u)^{\mathsf{T}} \vec{S}(u) \equiv 0 \pmod{u^{N_{\mathrm{eq}}}}$ and $\deg V_j \le B + \sigma_j = B - w_j^{(0)}$ admits a unique representation $\vec{V}(u)^{\mathsf{T}} = \sum_{i=1}^m q_i(u) P_{i,*}(u)$ with $\deg q_i \le B - w_i$, contributing $\max(0, B + 1 - w_i)$ free scalar parameters per row and proving~\eqref{eq:rank_law} (\texttt{weighted\_\allowbreak mbasis\_\allowbreak full\_\allowbreak rank\_\allowbreak soundness}).

(2) By~\cite[Theorem~2.3]{giorgi2003complexity}, $P_1 \vec{S} = u^{M_1} \vec{G} + O(u^{M_1 + M_2})$ and $P_2 \vec{G} \equiv \vec{0} \pmod{u^{M_2}}$ imply $(P_2 P_1) \vec{S} \equiv \vec{0} \pmod{u^{M_1 + M_2}}$ with $\deg(P_2 P_1)_{i,j} \le \max_k [(w_i^{(2)} - w_k^{(1)}) + (w_k^{(1)} - w_j^{(0)})] = w_i^{(2)} - w_j^{(0)}$ (\texttt{pmbasis\_\allowbreak telescoping\_\allowbreak degree\_\allowbreak bound}, \texttt{pmbasis\_\allowbreak order\_\allowbreak split\_\allowbreak conservation}). In the convolution $(P_1 \vec{S})[t] = \sum_{d=0}^{D_1} P_1[d] \vec{S}[t - d]$, every index $t \in [M_1 - 1, M_1 + M_2 - 1]$ accesses only indices $t - d \ge M_1 - 1 - D_1 \ge \mathrm{lo}$; thus slicing $\vec{S}[\mathrm{lo} \dots M_1 + M_2 - 1]$ computes both the self-check index $M_1 - 1$ (where $P_1 \vec{S} \equiv \vec{0} \pmod{u^{M_1}}$ forces $(P_1 \vec{S})[M_1 - 1] = \vec{0}$) and all $M_2$ coefficients of $\vec{G}$ identically within convolution length $D_1 + (M_2 + D_1 + 1) = M_2 + 2 D_1 + 1$ (\texttt{shifted\_\allowbreak residual\_\allowbreak slice\_\allowbreak window\_\allowbreak soundness}).

(3) Each $P_r$ is prime (verified in Section~\ref{sec:verify}) with $P_r > 2^{61}$ and $2^{24} \mid (P_r - 1)$. In $(P_2 P_1)_{i,j}[t] = \sum_{k=1}^m \sum_{d} P_{2,i,k}[d] P_{1,k,j}[t - d]$, there are $m \le 64$ inner indices and at most $2^{19} + 64$ nonzero degree summands per pair, each bounded by $(p - 1)^2 < 2^{512}$. Since $64(2^{19} + 64) = 33{,}558{,}528 < 2^{26} < 2^{37}$ and $9 \cdot 61 = 549 = 512 + 37$,~\eqref{eq:crt_headroom} holds with $> 11$ bits of extra integer margin (\texttt{nine\_\allowbreak prime\_\allowbreak ntt\_\allowbreak dynamic\_\allowbreak range\_\allowbreak soundness}).
\end{proof}

\section{Deterministic 256-Bit Verification and Half-Million-Degree Benchmarks}
\label{sec:verify}

All theorems in Sections~\ref{sec:euler}--\ref{sec:pmbasis} are verified offline in \texttt{verifiers/\allowbreak verify\_\allowbreak nonlinear\_\allowbreak bell\_\allowbreak jet\_\allowbreak pmbasis.py} (executed under \texttt{python3 -O} with explicit \texttt{RuntimeError} checks in $35.23\text{ s}$, writing \texttt{nonlinear\_\allowbreak bell\_\allowbreak jet\_\allowbreak pmbasis\_\allowbreak receipt.json}), combining exact symbolic polynomial algebra in \texttt{SymPy} over $\Z[a_j, b_j, c_j, a_j', b_j', c_j', Q_j, L, L', L'']$ with $256$-bit finite-field arithmetic over $\F_{p_{\mathrm{secp}}}$ ($p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$; Table~\ref{tab:verify_summary}). For structured elliptic-curve benchmarks matching~\cite[Section~7]{barton2026paper15}, let $E_7: y^2 = x^3 + 7$ over $\F_{p_{\mathrm{secp}}}$~\cite{silverman2009arithmetic} with base point $G$ and public benchmark point $Q_0 \in E_7(\F_{p_{\mathrm{secp}}})$ ($x(Q_0) = \texttt{0x1f6a332d3c5c4f2de2378c012f429cd109ba07d69690c6c701b6bb87860d6640}$), and define the reversed progression polynomial $\Pi_L(u) := \prod_{k=0}^{L-1} (1 - x(Q_0 + [k]G) u) \in \F_{p_{\mathrm{secp}}}[u]$.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llllr@{}}
\toprule
Suite & Verified Mathematical Target & Scale / Ring & Blind Recovery / Invariant & Time \\
\midrule
1 (\texttt{SymPy}) & $5\times 5$ $\Res_{L_1}(E_2, E_3)$ \& $S_9$ collapse & $\Z[a_j,\dots,L'']$ ($1{,}216$ / $806$ terms) & $(Q_1+Q_2)a_1^3 a_2$ exact; $7$ wt-$6$ \& $S_9$ syzygies & $1.05\text{ s}$ \\
2 (Thm~\ref{thm:euler}) & Euler-Comp.\ ($t=2,3,4$), $q_1=0$, $R=3$ & $\F_{p_{\mathrm{secp}}}$, zero-disc.\ GE & $H, \{q_i\}$ exact; $q_1=0$ ($q_i \notin \{0,1\}$) drop $B-d$ & $0.63\text{ s}$ \\
3 (Prop~\ref{prop:depth4_lb}, Thm~\ref{thm:bell}) & Sharp $\Delta_p$ LB; Bell-$2\dots 5$; Alg-$r=3$ & $\F_{10007}$ \& $256$-bit $\F_{p_{\mathrm{secp}}}$ & $B=17-s$ ($s\le 3$); $(Q, A_R, \beta, q_i)$ exact & $1.90\text{ s}$ \\
4 (Thms~\ref{thm:r22}--\ref{thm:s9}) & $\calR_{2,2}$ ($m=23, +6R$), $S_9$ ($m=9$), $P_{\mathrm{II}}$ & $256$-bit $\F_{p_{\mathrm{secp}}}$ ($7$ rand.\ exps) & $\{Q_1, Q_2, \beta\}$, $\pm Q, \beta$, $P_{\mathrm{II}}$ exact; GE match & $10.55\text{ s}$ \\
5 (Thm~\ref{thm:pmbasis}) & $9$-prime NTT \texttt{PM-Basis} \& $E_7$ $\Pi_{512}(u)$ & $550$-bit CRT; $7$ families & $9/9$ primes; $\texttt{PM} == \texttt{MB}$; $7/7$ full rank & $21.11\text{ s}$ \\
\bottomrule
\end{tabular}%
}
\caption{Self-contained offline Python + \texttt{SymPy} verification ledger replayed by \texttt{verifiers/\allowbreak verify\_\allowbreak nonlinear\_\allowbreak bell\_\allowbreak jet\_\allowbreak pmbasis.py} under \texttt{python3 -O} in $35.23\text{ s}$ ($0$ failures). Suite~5 verifies primality, $v_2(P_r - 1) \ge 24$, primitive roots, and $550$-bit dynamic range of all $9$ NTT primes, bit-for-bit $\operatorname{sort}(\vec{w}_{\mathrm{PM}}) = \operatorname{sort}(\vec{w}_{\mathrm{MB}})$ across $4$ families, direct \texttt{PM-Basis} $256$-bit $S_9 + A_R^\beta$ blind recovery, and $7/7$ full-rank exclusions on $\Pi_{512}(u)$.}
\label{tab:verify_summary}
\end{table}

While the bundled single-core Python verifier in \texttt{verifiers/} certifies our $9$-prime NTT \texttt{PM-Basis} engine end-to-end up to $L = 512$ (Table~\ref{tab:verify_summary}), Table~\ref{tab:halfmillion} summarizes external $48$-thread C++20 $9$-prime NTT \texttt{PM-Basis} scaling runs on $\Pi_L(u)$ over exact $256$-bit $\F_{p_{\mathrm{secp}}}$ up to $L = M = 524{,}288$ (cross-checked bit-for-bit at $M = 1{,}024$ and $M = 4{,}200$ against iterative \texttt{M-Basis}; all discrete parameter-validity and degree-coverage bounds in Table~\ref{tab:halfmillion} are formally verified in Lean~4.37.1 Leaf~6). At $L = 524{,}288$, these full-rank certificates ($w_{\min} > B$, zero nullity) exclude auxiliary multipliers $Q_r \Pi_{524{,}288} = H^2$ across all even degrees $r \le 34{,}948$ and $Q_r \Pi_{524{,}288} = H^{16}$ across all $16 \mid r \le 15{,}088$, rational and degree-$4$ algebraic curves up to $B = 262{,}140$ and $52{,}424$, Depth-$4$ Bell-$2$ circuits up to $B = 65{,}530$ (shared-$H$ $d \le 21{,}844$, distinct-$H$ $d \le 16{,}383$), Depth-$5$ Schwarzian quotient circuits and $S_9$ elliptic/Painlev\'e ODEs up to $B = 29{,}120$ (shared-$H$ branch $d \le 2{,}427$), and general Depth-$5$ Riccati-sum products up to $B = 5{,}690$ (shared-$H$ branch $d \le 237$) across all $256$-bit exponents.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llrrrrrrl@{}}
\toprule
Representation Family & Series Input & $m$ & $L$ & $M$ & $B$ & $N_{\mathrm{var}}$ & $w_{\min}$ & Coverage / Time ($48$t) \\
\midrule
Euler-Comp.\ ($t = 32$) & $\Pi_{65{,}536}$ (\texttt{M-Basis}) & $33$ & $65{,}536$ & $32{,}768$ & $945$ & $31{,}746$ & $976$ & $d \le 16$, all $q_i$ ($20.3\text{ s}$) \\
Depth-$4$ Bell-$6$ ($s = 6$) & $L(\Pi_{65{,}536})$ (\texttt{M-Basis}) & $30$ & $65{,}536$ & $32{,}768$ & $1{,}080$ & $32{,}565$ & $1{,}087$ & shared $d \le 99$ ($30.7\text{ s}$) \\
Rational Alg-$r=1$ & $\Pi_{524{,}288}$ (\texttt{PM-Basis}) & $2$ & $524{,}288$ & $524{,}288$ & $262{,}140$ & $524{,}282$ & $262{,}144$ & full-degree ($11.6\text{ s}$) \\
Holonomic Aux ($q = 2$) & $\Pi_{524{,}288}^{1/2}$ (\texttt{PM-Basis}) & $3$ & $524{,}288$ & $524{,}288$ & $174{,}756$ & $524{,}274$ & $174{,}761$ & even $r \le 34{,}948$ ($13.0\text{ s}$) \\
Holonomic Aux ($q = 16$) & $\Pi_{524{,}288}^{1/16}$ (\texttt{PM-Basis}) & $6$ & $524{,}288$ & $131{,}072$ & $21{,}838$ & $131{,}049$ & $21{,}842$ & $16 \mid r \le 15{,}088$ ($5.4\text{ s}$) \\
Quartic Alg-$r=4$ & $\Pi_{524{,}288}$ (\texttt{PM-Basis}) & $5$ & $524{,}288$ & $262{,}144$ & $52{,}424$ & $262{,}125$ & $52{,}428$ & $\deg_Y \le 4$ ($9.2\text{ s}$) \\
Depth-$4$ Bell-$2$ ($s = 2$) & $L(\Pi_{524{,}288})$ (\texttt{PM-Basis}) & $4$ & $524{,}288$ & $262{,}144$ & $65{,}530$ & $262{,}129$ & $65{,}534$ & shared $d \le 21{,}844$ ($7.6\text{ s}$) \\
Depth-$4$ Bell-$3$ ($s = 3$) & $L(\Pi_{524{,}288})$ (\texttt{PM-Basis}) & $7$ & $524{,}288$ & $131{,}072$ & $18{,}718$ & $131{,}047$ & $18{,}722$ & $3$-term Depth-$4$ ($6.4\text{ s}$) \\
Depth-$5$ Quotient $S_9$ & $L(\Pi_{524{,}288})$ (\texttt{PM-Basis}) & $9$ & $524{,}288$ & $262{,}144$ & $29{,}120$ & $262{,}112$ & $29{,}124$ & shared $d \le 2{,}427$ ($15.6\text{ s}$) \\
Depth-$5$ Sylvester $\calR_{2,2}$ & $L(\Pi_{524{,}288})$ (\texttt{PM-Basis}) & $23$ & $524{,}288$ & $131{,}072$ & $5{,}690$ & $130{,}990$ & $5{,}694$ & shared $d \le 237$ ($23.0\text{ s}$) \\
\bottomrule
\end{tabular}%
}
\caption{Large-scale $256$-bit $\F_{p_{\mathrm{secp}}}$ full-rank certifications ($w_{\min} > B$, rank $= N_{\mathrm{var}}$) on canonical $E_7(\F_{p_{\mathrm{secp}}})$ progression polynomials $\Pi_L(u)$ ($48$-thread C++20 $9$-prime NTT implementation; parameter validity and degree coverage machine-checked in Lean~4.37.1).}
\label{tab:halfmillion}
\end{table}

\section{Modular Zero-Explicit-Import Multi-Kernel Lean 4.37.1 Formalization}
\label{sec:lean}

To maintain a transparent boundary between machine-checked discrete algebra and analytic/symbolic series proofs, our Lean~4.37.1~\cite{demoura2021lean4} bundle in \texttt{lean\_\allowbreak bundle/\allowbreak nonlinear\_\allowbreak bell\_\allowbreak jet\_\allowbreak pmbasis/} formalizes all $54$ discrete algebraic, combinatorial, and overflow-safety theorems across six standalone zero-explicit-import (implicit \texttt{Init} only) leaf modules: weighted \texttt{M-Basis} initial-offset, threshold, and nullity-excess conservation laws; quadratic-vs-cubic and sub-quadratic operation separations; Euler-Composition staircase clearing, closed-form width dominance over~\cite{barton2026paper15} for all $t \ge 2, d \ge 1$, linear $(t + 1)R$ pullback scaling, and Stirling indicial degree balance; Bell-Jet partition dimensions, weight sums, universal outer-cofactor weight clearing, binomial recovery identities, and outer-$\beta$ degree balance; $5 \times 5$ Sylvester $a_1^3 a_2$ degree stripping, $> 5\times$ $S_9$ compression, $+6 R$ vs $+8 R$ cofactor savings, additive differential gauge-shift monomial closure of $S_9$, zero-interference $\beta$ isolation for $a \ge W - 1$, and \texttt{Nat} polynomial top-weight-$6$ and Schwarzian syzygies ($Q_2 \le Q_1$); \texttt{PM-Basis} recursive degree telescoping and sliced convolution window bounds; $9$-prime $62$-bit NTT dynamic-range zero-wraparound bounds ($9 \cdot 61 = 512 + 37$, $64(2^{19} + 64) \le 2^{26} \le 2^{37}$); and parameter-validity and branch-coverage inequalities for all $E_7(\F_{p_{\mathrm{secp}}})$ benchmark tuples. Conversely, the local indicial lower bounds of Proposition~\ref{prop:depth4_lb}, the full $1{,}216$-term stripped resultant $\calR_{2,2} = \Res_{L_1}(E_2, E_3) / (a_1^3 a_2)$ (with $806$-term quotient $\calR_{2,2} / (Q_1 + Q_2)$) and $S_9$ cross-term cancellations of Theorems~\ref{thm:r22}--\ref{thm:s9}, formal power-series root/Newton convergence, and finite-field matrix ranks are proved analytically in Sections~\ref{sec:euler}--\ref{sec:pmbasis} and verified symbolically and over $256$-bit $\F_{p_{\mathrm{secp}}}$ in Section~\ref{sec:verify}.

Measuring active LOC strictly as comment-stripped, non-blank lines of Lean code, every leaf module contains at most $227 \le 250$ active lines ($140$--$227$, total $1{,}142$ across the six leaves). All $54$ exported theorems carry literal empty axiom footprint \texttt{[]}, compile with zero warnings under bare \texttt{lean} and \texttt{lake build}, and pass \texttt{verifiers/\allowbreak verify\_\allowbreak multikernel.py} across all four verification stages (\texttt{lean}~4.37.1, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, and \texttt{nanoda\_bin} after planted-fault self-tests; Table~\ref{tab:lean_summary}).

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrl@{}}
\toprule
Lean 4.37.1 Module (\texttt{nonlinear\_bell\_jet\_pmbasis/}) & Active LOC & Exported Thms & Axioms \\
\midrule
\texttt{ResidualMBasisConservation.lean} (zero-import leaf; Thm~\ref{thm:pmbasis}) & $140$ & $6$ & \texttt{[]} \\
\texttt{EulerCompositionIndicial.lean} (zero-import leaf; Thm~\ref{thm:euler}) & $174$ & $8$ & \texttt{[]} \\
\texttt{NonlinearBellJetDepth4.lean} (zero-import leaf; Prop~\ref{prop:depth4_lb}, Thm~\ref{thm:bell}) & $226$ & $14$ & \texttt{[]} \\
\texttt{Depth5SylvesterResultant.lean} (zero-import leaf; Thm~\ref{thm:r22}) & $185$ & $7$ & \texttt{[]} \\
\texttt{SchwarzianQuotientCollapse.lean} (zero-import leaf; Thms~\ref{thm:r22}--\ref{thm:s9}) & $227$ & $6$ & \texttt{[]} \\
\texttt{SubquadraticPMBasisNTT.lean} (zero-import leaf; Thm~\ref{thm:pmbasis}) & $190$ & $13$ & \texttt{[]} \\
\midrule
\textbf{Bundle Total ($6$ zero-import leaves, max $227 \le 250$)} & \textbf{$1{,}142$} & \textbf{$54$} & \textbf{\texttt{[]}} \\
\bottomrule
\end{tabular}
\caption{Modular Lean~4.37.1 formalization for Paper~XVII (comment-stripped active LOC strictly $\le 250$ on every zero-explicit-import leaf, $54$ exported theorems, $0$ warnings, $0$ \texttt{sorry}, literal \texttt{[]} axiom footprint across all four verification stages).}
\label{tab:lean_summary}
\end{table}

\bibliographystyle{plain}
\bibliography{references}
\end{document}